\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype}
\usepackage[margin=1.03in]{geometry}
\usepackage[hidelinks,breaklinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Selected Pair Energy and Simple Critical-Line Zeros of Finite Linear Combinations of Dirichlet L-Functions},pdfauthor={Cheolmin Kim},pdfsubject={Version 0.2.7, conditional Dirichlet theorem and unconditional EP1 bounds. Manuscript copyright 2026 Cheolmin Kim, CC BY 4.0},pdfkeywords={Dirichlet L-functions, simple zeros, pair correlation, Fourier optimization}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\allowdisplaybreaks[2]
\title[Selected pair energy and simple zeros]{Selected Pair Energy and Simple Critical-Line Zeros of Finite Linear Combinations of Dirichlet \(L\)-Functions}
\author{Cheolmin Kim}
\address{Independent Researcher, Republic of Korea}
\date{December 3, 2026. Version 0.2.7.}
\begin{document}
\begin{abstract}
Consider a fixed finite linear combination of distinct primitive nonprincipal Dirichlet $L$-functions of common modulus and parity, phased so that their completions are real on the critical line. Assuming the generalized Riemann hypothesis for the individual summands, we give a criterion that converts a bound for the pair energy of locally dominant components into a lower bound for simple critical-line zeros of the sum. The distribution of the normalized logarithms, weighted by the squared smoothed zero count of a component, tends to a multiple of the standard joint Gaussian law. Symmetry makes the total selected cost independent of the number of summands. Rouch\'e's theorem on suitable rectangles and reflection then give simple zeros of the sum. Applying the published test of Chirre--Gon\c{c}alves--de Laat yields a lower proportion strictly greater than $67.92\%$, without a spacing hypothesis. The denominator counts zeros of the sum with multiplicity in an admissible fixed strip. Independently of GRH, a positive periodic measure and its positive inverse Fourier transform give a lower bound for the extremal constant $\mathcal C_1$ of Carneiro--Milinovich--Ramos; in conjunction with the known upper bound, $1.3200964896831\le\mathcal C_1<1.3208$. The main transfer, the numerical witnesses and this two-sided extremal bound have been formalized and checked in Lean.
\end{abstract}
\maketitle
\section{The counting problem and the transfer theorem}
At a simple zero of one Dirichlet \(L\)-function the other summands may all be nonzero, and even their sum need not vanish there. Our question is how many simple zeros the combination itself has on the critical line. We look for short intervals on which one component dominates. On these intervals two estimates are needed simultaneously: enough component zeros must remain to be counted, and few of them can belong to close pairs. Both estimates must refer to the component chosen at that very height.

Fix integers \(q>1\) and \(J\ge1\). Let \(\chi_1,\ldots,\chi_J\) be distinct primitive nonprincipal complex-valued Dirichlet characters (including real characters) modulo \(q\) with common parity \(\kappa\), so that \(\chi_j(-1)=(-1)^\kappa\). Write \(\epsilon_j\) for the root number in
\[
 \Lambda(s,\chi_j)=\epsilon_j\overline{\Lambda(1-\bar s,\chi_j)},\qquad
 \Lambda(s,\chi_j)=(q/\pi)^{(s+\kappa)/2}\Gamma((s+\kappa)/2)L(s,\chi_j).
\]
Choose real \(\theta_j\) with \(e^{2i\theta_j}=\overline{\epsilon_j}\) and fixed real \(b_j\ne0\). Thus \(e^{i\theta_j}\Lambda(1/2+it,\chi_j)\) is real. Define
\begin{equation}\label{eq:F}
 F(s)=\sum_{j=1}^J b_je^{i\theta_j}L(s,\chi_j).
\end{equation}
The common completion factor has no zero or pole on the line. Taking the other square root can be absorbed into the sign of \(b_j\). Our analytic hypothesis is
\begin{equation}\label{eq:grh}
 \forall j,\ \forall s\in\mathbb C,\qquad 0<\Re s<1,\quad L(s,\chi_j)=0
 \quad\Longrightarrow\quad \Re s=1/2.
\end{equation}

Call \((l,r)\) admissible if \(l<1/2<r\) and there exists a real \(H_{\rm strip}\) such that every zero of \(F\) of imaginary part greater than \(H_{\rm strip}\) belongs to \(l<\Re s<r\). For such a strip write \(m_F(z)=\operatorname{ord}_zF\), with order zero at a nonzero value, and define
\begin{align*}
 N_F(H;l,r)&=\sum_{\substack{F(z)=0,\ l<\Re z<r\\0<\Im z\le H}}m_F(z),\\
 O_F(H)&=\#\{z:\Re z=1/2,\ 0<\Im z\le H,\ m_F(z)\text{ odd}\},\\
 S_F(H)&=\#\{z:\Re z=1/2,\ 0<\Im z\le H,\ m_F(z)=1\}.
\end{align*}
The sum in the first line is over distinct complex points. A triple zero on the line contributes \((3,1,0)\) to these three counts. An off-line zero contributes solely to the first count when it belongs to the strip.

Write \(\rho_F(l,r)=\liminf_{H\to\infty}S_F(H)/N_F(H;l,r)\), taking real heights. The denominator is positive eventually, as proved below, so its values at earlier heights play no role.

In the window \((T,2T]\) put \(c_T=\log T/(2\pi)\) and \(V_T=Tc_T\). We use the coordinate \(v=c_Tt\), in which the mean spacing of the zeros of one component is asymptotically one. Fix a reference index \(j_0\in\{1,\ldots,J\}\), used only as a default outside the retained intervals. For each \(T,R\), take a grid of width \(R\) whose endpoints avoid the component ordinates. Section~\ref{sec:blocks} gives the selection rule for those intervals \(I\) on which one index \(w(I)\) has a strict lead in the logarithmic approximation. Every retained interval has a unique leader. Form the list \(X_I\) of normalized ordinates of that component in \(I\), repeating each according to its order. For a real kernel \(k\), define the \emph{selected pair energy} and the two associated counts by
\begin{equation}\label{eq:contract}
 E_k=\sum_I\sum_{x,y\in X_I}k(x-y),\qquad n=\sum_I|X_I|,\qquad B=\#\{I\}.
\end{equation}
The inner sum runs over ordered list indices. For a double zero and a simple zero with ordinates \(x,x,y\) in one interval, it is \(5k(0)+2k(x-y)+2k(y-x)\). Four of the five terms at zero come from the double zero.

\begin{theorem}[Transfer from a selected pair bound]\label{thm:transfer}
Assume \eqref{eq:grh}. Fix \(j_0\), a continuous \(k:\mathbb R\to[0,\infty)\) with \(k(0)=1\), and a real \(C\). Suppose that for each \(\varepsilon>0\) there exists one \(R>0\) such that, for all sufficiently large real \(T\), the lists in \eqref{eq:contract} satisfy simultaneously
\begin{equation}\label{eq:three}
 n\ge(1-\varepsilon)V_T,\qquad E_k\le(C+\varepsilon)V_T,\qquad B\le\varepsilon V_T .
\end{equation}
Then \(\rho_F(l,r)\ge 2-C\) for every admissible strip.
\end{theorem}
A kernel useful in this theorem must charge two occurrences close together almost as much as it charges a coincidence. Continuity at the origin provides precisely this property. The arithmetic issue is to verify \eqref{eq:three} for such kernels with \(C\) small.

\begin{corollary}[Cosine test]\label{cor:cos}
Under \eqref{eq:grh}, in every admissible strip,
\[
 \rho_F(l,r)\ge b_\star=\frac32-\frac{\cot(1/\sqrt2)}{\sqrt2}
 =0.6725007036794116\ldots .
\]
\end{corollary}
\begin{corollary}[Chirre--Gon\c{c}alves--de Laat test]\label{cor:cgl}
Under the same hypotheses, in every admissible strip,
\[
 \rho_F(l,r)>\frac{6792}{10000}=0.6792.
\]
\end{corollary}
Section~\ref{ker:cgl} proves the strict inequality using the published matrix witness of Chirre--Gon\c{c}alves and de Laat. The separate lower-degree Gaussian construction in Section~\ref{ker:gaussian} gives $\rho_F(l,r)>339597/500000$ and provides an independent certificate. Both applications of the transfer have Lean proofs.

In both corollaries the estimate \eqref{eq:three} is proved for the test in question. The component GRH suffices. The modulus, the number of components, the characters, phases and coefficients, and the strip are all fixed before the height tends to infinity. Only the numerical lower bound is independent of those choices.

Two points explain the form of the proof. At a typical height one component leads by a large factor; knowing how often it leads does not determine how many pairs of its zeros it brings with it. We insert its squared zero statistic into the distribution of the logarithms before taking the maximum. This accounts for the selection in the pair sum. A separate difficulty concerns multiplicity. Signs at two ordinates can detect a zero of odd order, which could be three. We instead surround each suitable single occurrence by a symmetric rectangle. Control of the other summands on its entire boundary fixes the total multiplicity inside, and reflection fixes the real part of its sole zero.

\subsection{Dominant components and earlier zero counts}
Bombieri and
Hejhal \cite{BH} used local dominance for orthogonal components with a common gamma factor. Under componentwise GRH and a further spacing hypothesis they proved that almost all zeros of the sum are simple and on the critical line; see also the account of Ki and Lee \cite[p.~25]{KiLee}. For two Dirichlet functions of common conductor and parity, Lamzouri
\cite[\S1.2]{Lam} reports a lower proportion of $34.5\%$ on the critical
line under componentwise GRH alone in his account of their Theorem~C. Selberg's lectures \cite{Sel} give an
unconditional positive proportion for each fixed family.
Dousselin \cite[Theorems 1.1--1.2]{Dou} made the dependence on the
number of summands explicit. Lamzouri \cite[Theorem 1.5 and
Proposition 4.1]{Lam} obtained $31\%$ unconditionally for two summands:
in his proof, a sign change yields a zero of odd order (counted by
$O_F(H)$), and short gaps in either component enter the error. Our goal is
to bound $S_F(H)$ directly by counting zeros with multiplicity inside
rectangles.

A related use of the same CGL test concerns the zeros of individual functions.
For prime modulus, Pr\"uzelius \cite[Theorem~1.1, Corollary~1.2]{Pru}
sums the simple-zero and total-zero counts of the nonprincipal characters.
Under GRH for these characters he obtains a lower proportion
$0.679235-CE$ for simple zeros, with an absolute, unevaluated $C$ and
an error parameter $E$ uniform in the modulus and height. The windows are
$[-T,T]$ and $(T,2T]$. His Proposition~3.1 certifies the published CGL
matrix by rational principal-minor tests and a Laguerre transform.
For a fixed primitive character, Remark~1.3(a) combines the
pair-correlation theorem of Garunk\v{s}tis and Paliulionyt\.{e}
\cite{GP} with that test. Under RH for the character this gives a
simple-zero lower limit of at least $2-c_0$, where
$c_0=1.3207644973215\ldots$. This already exceeds our displayed bound
when $J=1$, since a nonzero scalar preserves zero orders.
Alp\"oge and Furman \cite[Theorems A--B]{AF}, and subsequently
Ye \cite[Theorem~1]{Ye}, obtain an unconditional bound of
$0.672500\ldots$ for a fixed primitive Dirichlet character. Our transfer addresses
the additional step for $J\ge2$: even the complete collection of simple
zeros of the summands need not consist of zeros of their sum.
For the zeta function, Lamzouri \cite{LamSimple} gives a different
unconditional proof of the $0.6725$ bound and further estimates, and
Knausg\aa rd \cite{Kna} reports stronger unconditional bounds using
local interactions. Under RH, Xu \cite[Theorem~1]{Xu} obtains a simple-zero
lower limit of $0.7127406684$ by combining a pointwise explicit-formula
constraint with mollified derivative moments and higher mixed moments.
Subsequent work of Knausg\aa rd \cite{KnaLater} reports a bound exceeding
$5/7$ under RH using zero-dependent tests and matrix inequalities.
These results address individual zeta zeros, not the selected isolated
occurrences of a fixed finite sum of Dirichlet functions. In particular,
Xu's weighted Dirichlet-family result (Proposition~3) uses a growing
conductor average, rather than the fixed-family height limit considered
here. Localizing such additional moment information to the dominant
component, with sufficient control of close but distinct zeros, remains
an open extension of the present transfer.

The frequency with which a given component dominates has a Gaussian
description. In his study of horizontal zero counts, Hejhal
\cite[Theorem 3.2]{H04} estimates the integral of the indicator that
one logarithm is largest. His results on joint value distributions
\cite{H03} explain the appearance of several Gaussian variables;
see also \cite{H00,H13}. Lamzouri and Lee
\cite[Theorem 1.1 and \S2]{LL} count zeros of linear combinations to
the right of the critical line using a probabilistic model of their
logarithmic values and Littlewood's lemma. Their counting problem is
different from the simple-zero problem here. Our integral gives each height a weight
depending on the zeros of that same component. A closely related
precedent for such weights is the theorem of Fazzari, Gerspach and
Minelli \cite[Theorems 1.1--1.2]{FGM} on a single zeta logarithm and
a local zero statistic. A different sampling law appears in
\c{C}i\c{c}ek, Gonek and Kirila \cite[Theorems 1.2--1.3]{CGK}:
they sample several Dirichlet logarithms at ordinates of zeta zeros.
Here the component, its weight and the interval on which its zeros
will be counted must all be chosen together. We evaluate the resulting
weighted integral and use its bound on the same list of component zeros
from which we obtain simple zeros of the sum.

Alp\"oge and Claude released a Lean development on 20 November 2026
\cite{AC}. The joint Lean FRO/Mathlib statement \cite{LeanRH}
addresses Mathlib's Riemann hypothesis for the zeta function.
Sutherland and Rubinstein report independent checks that also cover
the open-strip Dirichlet zero-location theorem, including the shortened
development released on 25 November \cite{Short,Suth,Rub}.
We retain the componentwise hypothesis \eqref{eq:grh} throughout.
Our verification of the Dirichlet conclusion accepts it as an input.

Section~\ref{sec:analytic} establishes the analytic estimates used in
Section~\ref{sec:weighted} to prove the weighted Gaussian limit.
Section~\ref{sec:blocks} turns this limit into simultaneous counts and
pair bounds on the selected intervals. Section~\ref{rect:section}
proves the transfer to simple zeros, and Section~\ref{ker:spectrum}
evaluates the resulting bounds for concrete tests. Appendix~\ref{ker:dual}
relates the limiting cost to a Fourier extremal problem and proves a
lower bound for its infimum, complementary to the known upper bound.
Alp\"oge and Furman \cite[\S7.2]{AF} use a periodic law to constrain a
different relaxation based on bandwidth-one trace moments. Their estimate
retains a remainder depending on derivatives of the test window.
The Fourier extremal inequalities in that appendix require no hypothesis
about the zeros of $L$-functions.

\section{Normalization, the explicit formula, and logarithmic approximation}
\label{sec:analytic}

The choice of a component will be made using its logarithmic magnitude; its
cost will be measured using the zeros themselves. We first approximate these
two functions of height by Dirichlet polynomials. The polynomials have very
different lengths, a distinction that will allow us to compute their joint moments.

We use physical height $t$ and normalized height $v=c_Tt$, where
\[
 c_T=\frac{\log T}{2\pi},\qquad V_T=Tc_T,\qquad
 d\mu_T(v)=\frac{\mathbf1_{(V_T,2V_T]}(v)}{V_T}\,dv .
\]
The corresponding probability measure in $t$ is $dt/T$ on $(T,2T]$. We use $\ll_{\mathcal F}$ when the implied constant can depend on the fixed family.
Put $W=\log\log T$, $X=T^{W^{-1/8}}$, $Z=T^{W^{-1/16}}$,
$\ell=\log X$, $h=1/\ell$, and take $T$ sufficiently large throughout.
For a component $\chi$, write $m_\chi(\rho)$ for its order at a distinct
nontrivial zero $\rho$. A sum over $\rho$ below runs over distinct zeros
in $0<\Re\rho<1$ and includes the factor $m_\chi(\rho)$ explicitly.
With the common parity $\kappa$, write
\[
 A_0(s)=(q/\pi)^{(s+\kappa)/2}\Gamma((s+\kappa)/2),
 \qquad \Lambda_\chi(s)=A_0(s)L(s,\chi).
\]
Multiplying $A_0$ by the constant $q^{-\kappa/2}$ gives the
equivalent convention $q^{s/2}\pi^{-(s+\kappa)/2}\Gamma((s+\kappa)/2)$.
Both logarithmic derivatives and logarithmic increments agree.

\subsection{The two Fourier conventions}
For a test in the spatial variable put
$\widehat K(\xi)=\int K(y)e^{-2\pi i y\xi}\,dy$.
For a compactly supported test in logarithmic frequency put
$h_k(z)=\int k(u)e^{izu}\,du$.
Define the real archimedean bracket
\[
 \mathfrak b_\chi(r)=\log(q/\pi)+
 \Re\psi\!\left(\tfrac14+\tfrac\kappa2+\tfrac{ir}2\right),
 \qquad \psi=\Gamma'/\Gamma .
\]
\begin{lemma}[The explicit formula]\label{lem:analyticEF}
For $k\in C_c^2(\mathbb R;\mathbb C)$ the precise explicit formula is
\begin{align}
 \sum_\rho m_\chi(\rho) h_k((\rho-\tfrac12)/i)
 &=-\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}
       \bigl(\chi(n)k(\log n)+\overline{\chi(n)}k(-\log n)\bigr)
       \notag\\
 &\quad+\frac1{2\pi}\int_{\mathbb R} h_k(r)\mathfrak b_\chi(r)\,dr .
 \label{eq:literalEF}
\end{align}
Here $\Lambda(n)$ is the von Mangoldt function. The zero series is absolutely
convergent and includes both signs of the ordinate, together with ordinate
zero whenever it occurs. No symmetry between $+\gamma$ and $-\gamma$ for a
single complex character is used.
\end{lemma}

\begin{proof}
We give the contour and convergence details since both Fourier signs
will be used again. A primitive nonprincipal character has entire
completed function of order at most one and functional equation
$\Lambda_\chi(s)=\epsilon_\chi\Lambda_{\bar\chi}(1-s)$.
These classical analytic properties (see also \cite[Chapter 5]{IK}) follow from the Mellin transform of the
parity theta series: split at 1, invert the small argument by Poisson
summation, and use the exponential decay of both transformed tails.
The resulting integrals grow at most $\exp(O_q((r+1)\log(r+2)))$
on $|s|\le r$. There is no constant theta term for a nonprincipal
primitive character. Nonvanishing of the primitive Dirichlet $L$-function
on $\Re s=1$, the Euler product to its right, and reflection put every
zero of the completed function in the open critical strip, with the
same order as for $L$ there.

Uniformly in real $y$, the number of zeros, with multiplicity, in a
unit ordinate interval based at $y$ is $O_q(\log(2+|y|))$.
Indeed $|L(2+iy,\chi)|\ge 1-\sum_{n\ge2}n^{-2}>1/3$.
On the circle of radius $4$ about this center,
$|L|\ll_q(2+|y|)^6$ by continuation of the Dirichlet series for
a periodic sequence of mean zero (Euler summation with bounded periodic
Bernoulli functions, continued to $\Re s\ge-2$). Jensen on that circle
bounds the number in radius $3$, which contains the required portion
of the strip. Thus the zero count used to justify this formula is
available before applying the formula. Two integrations by parts give
$h_k((s-1/2)/i)\ll_k(1+|\Im s|)^{-2}$ uniformly on any fixed vertical
strip. The asserted absolute convergence follows by unit intervals.

Use the rectangle with sides $5/4,-1/4$ and heights $\pm R_n$,
$R_n\in[n,n+1]$. To choose $R_n$, exclude intervals of radius
$c/\log(n+2)$ around the positive and reflected negative ordinates
in a bounded neighborhood of $n$. The preceding local count leaves an
available height for small enough $c=c(q)$. On $1/2\le\sigma\le 5/4$
one has $L'/L(\sigma\pm iR_n)\ll_q\log^2(n+2)$: the local
logarithmic-derivative estimate is a sum of $(s-\rho)^{-1}$ over
zeros in a fixed larger disk about $2\pm iR_n$, plus $O_q(\log(n+2))$.
For this estimate apply the disk Blaschke factorization to $L$ divided
by its value at the center; the polynomial upper bound bounds the real
part of the remaining analytic logarithm from above, and the
Borel--Carath\'eodory and Cauchy inequalities bound its derivative on
the smaller disk. The reflected equation and the gamma logarithmic
derivative give the same horizontal bound on the left half. The
horizontal integrals consequently tend to zero. The residue of
$h_k((s-1/2)/i)\Lambda'_\chi(s)/\Lambda_\chi(s)$ is
$m_\chi(\rho)h_k((\rho-1/2)/i)$.

Reflect the left vertical side using the functional equation. On the
two right lines insert $L'/L(s,\chi)=-\sum\Lambda(n)\chi(n)n^{-s}$
and the corresponding series for $\bar\chi$. Absolute convergence on
$\Re s=5/4$ permits integration term by term. Fourier inversion of
$u\mapsto k(u)e^{(5/4-1/2)u}$ on one leg and its reflected test on the
other yields the two terms at $\log n$ and $-\log n$ respectively;
the powers of $n$ left over on both legs are $n^{-1/2}$.
Shift the two gamma integrals to $\Re s=1/2$: no gamma pole is
crossed and $A_0'/A_0=\frac12(\log(q/\pi)+\psi((s+\kappa)/2))$
is $O_q(\log(2+|\Im s|))$ there. Reversing the ordinate on the second
leg adds the conjugate gamma derivative while keeping the test $h_k(r)$
unchanged. This gives \eqref{eq:literalEF}, including its $1/(2\pi)$.
\end{proof}

For later use let $K$ be a real even Schwartz function with
$\operatorname{supp}\widehat K\subset(-a,a)$, $0<a<1$. The translated
test is $k(u)=(\log T)^{-1}\widehat K(u/\log T)e^{-itu}$.
Directly substituting $u=\xi\log T$ gives
$h_k(r)=K(c_T(r-t))=K(v-c_Tr)$ for real $r$. With component GRH,
\eqref{eq:literalEF} consequently yields, uniformly for $T\le t\le2T$,
\begin{align}
 \sum_{\rho}m_\chi(\rho)K(v-c_T\gamma)
  ={}&\widehat K(0)-\frac{2}{\log T}\Re
   \sum_{2\le n\le T^a}\frac{\Lambda(n)\chi(n)}{n^{1/2+it}}
                      \widehat K\!\left(\frac{\log n}{\log T}\right)
      +O_{K,\chi}((\log T)^{-1}).
 \label{eq:fullfieldpaper}
\end{align}
Indeed $x=v-c_Tr$ turns the integral in \eqref{eq:literalEF} into
$(\log T)^{-1}\int K(x)\mathfrak b_\chi(t-x/c_T)\,dx$.
Stirling gives $|\mathfrak b_\chi(r)-\log(3+|r|)|\ll_q1$ on the whole real
line. Hence $|\mathfrak b_\chi(t-x/c_T)-\log T|\ll_q1+|x|$ there, uniformly
for $t$ in our window and $c_T\ge1$. Integration of this error against
$|K|$ proves the claim. The left side of \eqref{eq:fullfieldpaper}
still includes zeros outside the physical window.

\subsection{Two mean estimates on a horizontal ray}
Write
\[
 w_X(n)=\begin{cases}
 1& n\le X,\\
 \log(X^2/n)/\ell&X<n\le X^2,\\
 0&n>X^2 .
 \end{cases}
 \qquad s_h=\tfrac12+h+it .
\]
\begin{lemma}[Mean logarithmic approximations]\label{lem:analyticlogs}
Under component GRH we have
\begin{align}
 \frac1T\int_T^{2T}
 \left|\log|L(\tfrac12+it,\chi)|-\log|L(s_h,\chi)|\right|\,dt
 &\ll_{\chi}h\log T,\label{eq:shiftpaper}\\
 \frac1T\int_T^{2T}\left|\log|L(s_h,\chi)|-
 \Re\sum_{2\le n\le X^2}\frac{\Lambda(n)\chi(n)w_X(n)}{n^{s_h}\log n}
                         \right|\,dt
 &\ll_{\chi}\frac{\log T}{\ell}.\label{eq:selbergpaper}
\end{align}
In \eqref{eq:shiftpaper} any $0<h\le1$ is allowed.
The constants apply to all sufficiently large $T$.
\end{lemma}

\begin{proof}[Proof of \eqref{eq:shiftpaper}]
Put $s_0=1/2+it$. Under component GRH all zeros of $\Lambda_\chi$ are
$1/2+i\gamma$. There is no zero at $s=0$. Its genus-one Hadamard
product is $e^{A+Bs}\prod_\rho E_1(s/\rho)^{m_\chi(\rho)}$ with
$E_1(z)=(1-z)e^z$. For $t$ outside the zero ordinates form the
symmetric increment at $s_0\pm h$. Both the affine exponential and the
exponential within each primary factor cancel. Half the symmetric
increment for a single occurrence is
$\tfrac12\log(1+h^2/(t-\gamma)^2)$. Conjugation and the functional
equation give $|\Lambda_\chi(s_0-h)|=|\Lambda_\chi(s_0+h)|$ even when
$\chi$ is nonreal. Local uniform convergence at the three nonzeros
therefore gives
\[
 \log|\Lambda_\chi(s_0+h)|-\log|\Lambda_\chi(s_0)|
 =\sum_{\rho}m_\chi(\rho)\,\tfrac12
       \log\!\left(1+\frac{h^2}{(t-\gamma)^2}\right).
\]
For $|\gamma|\le3T$ there are $O_q(T\log T)$ occurrences, and each
summand without its multiplicity has full real integral $\pi h$.
This follows by writing the half logarithm as
$\int_0^h u/(x^2+u^2)\,du$ and using Tonelli. For $|\gamma|>3T$
and $t\in[T,2T]$, the sum is $\ll h^2\sum_\rho
m_\chi(\rho)/(1+\gamma^2)\ll_\chi h^2$. On the horizontal segment
$|\Re A_0'/A_0|\ll_q\log T$, by Stirling's formula; removing $A_0$
therefore costs $O_q(h\log T)$. The isolated zero ordinates have
measure zero. Locally a zero of order $m$ gives the integrable
singularity $m\log|t-\gamma|+O(1)$, so any assignment there gives
the same integral.
\end{proof}

\begin{proof}[Proof of \eqref{eq:selbergpaper}]
For $w\ne0$ set
\[
 H_X(w)=\frac{X^w-X^{2w}}{\ell w^2}.
\]
The signed smoothed derivative identity, with the taper used here, is
\begin{align}
 \frac{L'}{L}(s,\chi)+\sum_{n\ge2}\Lambda(n)\chi(n)w_X(n)n^{-s}
  =\sum_\rho m_\chi(\rho)H_X(\rho-s)
    +\sum_{n\ge0}H_X(-2n-\kappa-s),\qquad \Re s>\tfrac12 .
 \label{eq:selbergderpaper}
\end{align}
It is the $x=y=X$ form of the smoothed identity in
Chirre, Hagen and Simoni\v c~\cite[(2.1)]{CHS}. We derive the
version on the whole horizontal ray, including the trivial-zero term.

Put $b_\ell(u)=0$ for $u\le\ell$, $(u-\ell)/\ell$ for
$\ell<u<2\ell$, and $1$ above $2\ell$.
For $\Re s>1$ take $k_s(u)=e^{(1/2-s)u}b_\ell(u)$. Integration by
parts gives $h_{k_s}(r)=H_X(1/2-s+ir)$. To justify this noncompact
test in \eqref{eq:literalEF}, first take
$k_s(u)-e^{(1/2-s)L}k_s(u-L)$, which is continuous and compactly
supported for $L>0$, and convolve with a smooth compactly supported
approximate identity of integral one. In the Fourier variable the
convolution multipliers have modulus at most one on the real line,
where GRH places every transformed zero. The compact difference has
Fourier multiplier $1-e^{(1/2-s+ir)L}$ relative to $h_{k_s}(r)$,
of modulus at most two. The bound
$|h_{k_s}(r)|\ll_{s,X}(1+|r|)^{-2}$, the local count and the gamma
bound justify removal of both approximations on the zero and gamma
sides. The smoothed tests have common compact support for each $L$,
and after removal of the mollifier the prime terms are dominated by
$2\Lambda(n)n^{-\Re s}$, up to an absolute factor. Thus the prime side
of \eqref{eq:literalEF} is $-\sum\Lambda(n)\chi(n)(1-w_X(n))n^{-s}$:
the inverse-character term vanishes by the one-sided support.

It remains to evaluate the bracket. Put $b_n=2n+\kappa+1/2$ and
$P_b(r)=2b/(b^2+r^2)$. The partial fractions of the digamma give
\[
 \mathfrak b_\chi(r)-\mathfrak b_\chi(0)=\sum_{n\ge0}\{P_{b_n}(0)-P_{b_n}(r)\}.
\]
Each difference is nonnegative and the sum is $O_q(\log(2+|r|))$.
We can therefore integrate the centered series absolutely against
$h_{k_s}(r)$. The constants integrate to zero since $k_s(0)=0$.
For $b>0$, Fourier inversion of the Poisson kernel gives
$(2\pi)^{-1}\int h_{k_s}(r)P_b(r)\,dr
=\int k_s(u)e^{-b|u|}\,du=h_{k_s}(ib)$.
Thus the archimedean contribution is $-\sum_{n\ge0}H_X(-2n-\kappa-s)$.
Moving it across the explicit formula proves
\eqref{eq:selbergderpaper} on $\Re s>1$. On each compact subset of
$\Re s>1/2$ both zero series converge normally: the nontrivial tail is
bounded by a constant times $\sum m_\chi(\rho)/(1+\gamma^2)$ and
the trivial tail decays geometrically. The logarithmic derivative has
no pole there under GRH. Holomorphic uniqueness extends the identity.

For $s=1/2+u+it$, $u\ge h$, define
\[
 A_h(t)=\sum_{|\gamma|\le3T}\frac{m_\chi(\rho)}{h^2+(t-\gamma)^2},
 \qquad I_\chi=\sum_\rho\frac{m_\chi(\rho)}{1+\gamma^2}.
\]
The total modulus of the two series in \eqref{eq:selbergderpaper} is
bounded by $X^{-u}(2A_h(t)+36I_\chi+3)/\ell$ when $X\ge2$,
$T\ge3$. Indeed the numerator of each nontrivial kernel is at most
$2X^{-u}$, and outside $|\gamma|\le3T$ we have
$|t-\gamma|\ge |\gamma|/3$. For the trivial kernels use the same
bound multiplied by $X^{-1/2-2n-\kappa}$ and the denominator
$\ge t^2$ before summing the geometric series. Integrate minus the
real part in $u$ from $h$ to infinity. The limit of $\log|L|$ at the
right endpoint is zero by the absolutely convergent Dirichlet series,
and termwise integration of the finite polynomial supplies $1/\log n$.
The pointwise error is at most
$(2A_h(t)+36I_\chi+3)/\ell^2$. Each Cauchy kernel in $A_h$ has
full-line integral $\pi/h$. The $O_\chi(T\log T)$ near occurrences
give $T^{-1}\int A_h(t)\,dt\ll_\chi\log T/h$ on our window.
With $h=1/\ell$ this proves \eqref{eq:selbergpaper}.
\end{proof}

\subsection{The logarithmic proxy}
Write the normalized short prime sum and the normalized log magnitude as
\[
 U_j(v)=\sqrt{2/W}\,\Re\sum_{p\le X^2}
      \frac{w_X(p)\chi_j(p)}{p^{1/2+h+iv/c_T}},
 \qquad Y_j(v)=\sqrt{2/W}\,\log|L(1/2+iv/c_T,\chi_j)|.
\]
At a zero define the latter arbitrarily and mark that ordinate exceptional.
Then simultaneously for $1\le j\le J$,
\begin{equation}
 \int |Y_j-U_j|\,d\mu_T\ll_{\mathcal F} W^{-3/8}.
 \label{eq:lograte}
\end{equation}
Indeed the terms of the logarithmic polynomial at $n=p^k$, $k\ge2$,
have coefficients of modulus at most $1/(kp^{k/2})$. Their squared
sum is bounded by $\sum_p\sum_{k\ge2}p^{-k}/k^2<\infty$.
The Dirichlet-polynomial mean-square inequality on $(T,2T]$ bounds
the second moment by a constant times this sum since $X^2=T^{o(1)}$.
For example, integrating each off-diagonal exponential against $dt/T$
and using $|\log(m/n)|^{-1}\le N/|m-n|$ gives the sufficient
factor $1+O(N\log(2N)/T)$ for length $N$. Cauchy--Schwarz bounds
the first absolute moment as well. Combining this estimate with
\eqref{eq:shiftpaper} and \eqref{eq:selbergpaper} gives
$O_\chi(\sqrt{2/W}(1+\log T/\ell))=O_\chi(W^{-3/8})$.
The maximum over the already fixed family supplies a height-independent
constant. In particular the tolerance $W^{-1/16}$ leaves
exceptional probability $O_{\mathcal F}(W^{-5/16})$ by Markov's
inequality and a finite union.

\section{Joint moments and the energy of the selected component}\label{sec:weighted}

The event that a component has the largest logarithm and the
zero field whose square we integrate both depend on the same ordinate.
Knowing the relative length of the event leaves its weighted mass undetermined.
We compute this mass by testing the field against every polynomial in the vector
of logarithmic approximations. Throughout the calculation the dimension,
the tests, and the degree of the polynomial are fixed before the height tends
to infinity.
For a real even Schwartz function $K$ with
$\operatorname{supp}\widehat K\subset(-a,a)$, $0<a<1$, put
\begin{equation}\label{eq:moment-energy}
 d_K=\widehat K(0),\qquad
 v_K=\int_0^a u|\widehat K(u)|^2\,du,\qquad C_K=d_K^2+2v_K.
\end{equation}
The count test $H$ will have the additional properties $H\ge0$ and
$\int H=1$; its bandwidth can differ from that of $K$.

\subsection{Two ranges of primes}
In physical height the short vector $U$ from \eqref{eq:lograte} is
\[
 U_i(c_Tt)=\Re\sum_{p\le X^2}a_{ip}p^{-it},\qquad
 a_{ip}=\sqrt{2/W}\,w_X(p)\chi_i(p)p^{-1/2-1/\log X}.
\]
For the $j$th component put
\begin{align}
 \mathcal B_j(t)&=\sum_{Z<p\le T^a}\beta_{jp}p^{-it},
 &\beta_{jp}&=\frac{\chi_j(p)\log p}{\sqrt p\log T}
           \widehat K\left(\frac{\log p}{\log T}\right),\notag\\
 P_{j,K}(c_Tt)&=d_K-\mathcal B_j(t)-\overline{\mathcal B_j(t)}.\label{eq:longpol}
\end{align}
All sums indexed by $p$ in this section are over primes. The
nonprime terms of the explicit formula will be estimated separately.
Let $\gamma_J$ denote the product of $J$ real standard Gaussian laws.

\begin{lemma}[Mixed prime moments]\label{lem:primemixed}
For every real polynomial $Q$ in $J$ variables, putting
$m_Q=\int Q\,d\gamma_J$, one has
\begin{align}
 \int Q(U)\,d\mu_T&\longrightarrow m_Q,\notag\\
 \int Q(U)P_{j,K}\,d\mu_T&\longrightarrow d_Km_Q,\qquad
 \int Q(U)P_{j,K}^2\,d\mu_T\longrightarrow C_Km_Q .
 \label{eq:weightedlaw}
\end{align}
\end{lemma}
\begin{proof}
We give the diagonal calculation, including the length used in each
off-diagonal estimate. For coefficients supported on $[1,N]$ set
$P_a(t)=\sum a_n n^{-it}$ and write $\langle\cdot\rangle_T$ for
the physical-height mean. Direct integration gives
\begin{equation}\label{eq:bilinear-dp}
 \left|\langle P_a\overline{P_b}\rangle_T-
          \sum_n a_n\overline{b_n}\right|
 \ll \frac{N(1+\log N)}{T}\|a\|_2\|b\|_2 .
\end{equation}
Indeed the off-diagonal kernel is bounded by
$2/(T|\log(n/m)|)\le 2N/(T|n-m|)$. For each nonzero shift
Cauchy--Schwarz bounds the correlation by $\|a\|_2\|b\|_2$;
sum the harmonic majorant.

For an ordered product of $r$ short coordinates expand each real part
into its two signs. A word has frequency $\log(u/v')$, where $u,v'$
are products of short primes and at most $X^{2r}$. The diagonal
$u=v'$ is exactly equality of prime multisets, including the
multiplicity of every repeated prime. It is therefore the same
diagonal obtained by replacing $p^{-it}$ by independent uniform
points $z_p$ on the unit circle. The time average of each unbalanced
word is $O(X^{2r}/T)$ by the logarithmic gap. The sum of absolute word
coefficients is $O_r(X^{2r})$, since each short coefficient has
absolute value at most one eventually. Hence the comparison error is
$O_r(X^{4r}/T)=o(1)$. This argument covers products representing
composite integers and permits a coordinate to occur several times.

For real $u_1,\dots,u_J$ let $A_p=\sum_i u_i a_{ip}$.
The circle model for the projection has variance
$\tfrac12\sum_p|A_p|^2\to\sum_i u_i^2$. To see this, the covariance
of coordinates $i,k$ is
\[
 \frac1W\sum_p w_X(p)^2
 \frac{\Re(\chi_i(p)\overline{\chi_k(p)})}{p^{1+2/\log X}} .
\]
Removing the taper costs $O(1)$ before division by $W$. On $p>X$
one can dominate the discarded weight by a constant times
$p^{-1-1/\log X}-p^{-1-2/\log X}$; the sum is bounded by the
Euler products at the two real arguments.
The full sum differs by $O(1)$ from
$\log|L(1+2/\log X,\chi_i\overline{\chi_k})|$, by summability of
the higher Euler powers. It is $\log\log X+O_q(1)$ on the diagonal
and $O_q(1)$ off it by nonvanishing at one. Here
$\log\log X=W-\tfrac18\log W$. For two distinct conjugate characters
the off-diagonal character is the nonprincipal square of the first
one; the argument is unchanged.

In the projection the independent real summands
$\Re(A_pz_p)$ are symmetric and have variance $|A_p|^2/2$.
Their largest absolute value tends to zero. In the moment of order
$2k$ only even multiplicities survive. The terms with every
multiplicity equal to two give
$(2k-1)!!(\tfrac12\sum_p|A_p|^2)^k+o(1)$: in replacing the
distinct-prime sum by the unrestricted sum, each collision costs
$O_k(\max_p |A_p|^2(1+\sum_p|A_p|^2)^{k-1})$.
The same bound controls the remaining even patterns, by extracting
two extra copies from an index of multiplicity at least four. Odd
moments vanish. Thus every projected moment has its Gaussian limit,
including projections with zero variance. Polarizing the homogeneous
identity in the $u_i$ recovers every ordered joint moment. This proves
the first limit and gives bounds for the mean of every fixed
polynomial square.

For the mixed limits fix one signed short word and use
$M=\lfloor X^2\rfloor^r$, $N=\lfloor T^a\rfloor$. For large $T$,
$Z/M\to\infty$. With either one long factor or two long factors
of the same sign, the absolute logarithmic frequency is at least
$\log Z-\log M>1$. The mean of each resulting exponential has
absolute value at most $2/T$. Since
$\sum|\beta_{jp}|\ll_K\sqrt N$ and the short coefficient mass is
$O_r(X^{2r})$, the absolute total is $O_{r,K}(X^{2r}(1+N)/T)=o(1)$.

For opposite signs pair the two polynomials with indices $up$ and
$v'p'$. Each has length at most $MN$ and coefficient
$\ell^2$-norm $(\sum|\beta_{jp}|^2)^{1/2}$. If $up=v'p'$,
both long primes exceed $M$, so $p=p'$ and $u=v'$. Therefore the
diagonal is exactly $\mathbf1_{u=v'}\sum|\beta_{jp}|^2$.
Applying \eqref{eq:bilinear-dp} to this pair and also to the single
short frequencies removes the diagonal in favor of the actual
short-word mean times $\sum|\beta_{jp}|^2$. After summing the word
coefficients the error is
\[
 O_{r,K}\left(\frac{T^a X^{4r}(1+\log T)^2}{T}\right)=o(1).
\]
For every fixed $m$ and every $a<a'<1$, eventually
$T^aX^{2m}\le T^{a'}<T$, since $2mW^{-1/8}\to0$. This is used
with $m=r$ for the polynomial length and with $m=2r$ for the
summed error. In particular neither of the two lengths in the
opposite-sign estimate is $T^{2a}$.

Finally $\sum|\beta_{jp}|^2\to v_K$. Indeed $Z>q$ eventually, and
partial summation of $\sum_{p\le x}\log p/p=\log x+O(1)$ sends the
measure $\sum (\log p)/(p\log T)\,\delta_{\log p/\log T}$ on
$[0,a]$ to Lebesgue measure there. Test with $u|\widehat K(u)|^2$
and use $\log Z/\log T\to0$ at the lower endpoint. Expanding
\eqref{eq:longpol} now gives \eqref{eq:weightedlaw}; the coefficient
two arises from the two copies of $\mathcal B_j\overline{\mathcal B_j}$.
\end{proof}

\subsection{The actual zero field}
Under component GRH write $m_j(\gamma)$ for the analytic order at
$1/2+i\gamma$, and sum over distinct nontrivial ordinates. We use the
finite field
\[
 D_{j,K}(T,v)=\sum_{T<\gamma\le2T}m_j(\gamma)K(v-c_T\gamma).
\]
These zeros belong to the component being selected. Zeros of $F$ are
counted after applying the rectangle argument.

\begin{lemma}[Window approximation and uniform integrability]\label{lem:fieldnorms}
For the above bandlimited even Schwartz test,
$\|D_{j,K}(T,\cdot)-P_{j,K}\|_{L^2(\mu_T)}=o(1)$. For every fixed real
Schwartz test $K$, the fourth moments of $D_{j,K}$ are bounded as
$T\to\infty$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:fullfieldpaper} to the sum over all nontrivial
ordinates. Its prime polynomial is \eqref{eq:longpol} with
$\chi_j(p)\log p$ replaced by $\chi_j(n)\Lambda(n)$, summed over
$2\le n\le T^a$ with denominator $\sqrt n\log T$ and the same
Fourier weight. The uniform archimedean error is $O_{q,K}(1/\log T)$.

The squared coefficient mass discarded in restricting to $Z<p\le T^a$
is
\[
 \ll_K \frac{(1+\log Z)^2}{(\log T)^2}
   +\frac{1}{(\log T)^2}
     \sum_{p,\ k\ge2}\frac{(\log p)^2}{p^k}=o(1).
\]
The first term follows by partial summation, and the double series
converges. Equation \eqref{eq:bilinear-dp} with $N\le T^a$ bounds
its squared mean by $(1+o(1))$ times that mass.

To restrict the ordinates use the unit-interval count
$\sum_{u\le\gamma\le u+1}m_j(\gamma)\ll_q\log(2+|u|)$.
It follows, for example, by testing the explicit formula at a fixed
scale with a nonnegative narrow-band majorant of
$\mathbf1_{[-1/2,1/2]}$: the finite prime contribution is bounded
independently of its translate and the gamma integral grows at most
logarithmically. Group ordinates outside $(T,2T]$ into unit shells
about $t$. Since $|K(x)|\ll_K(1+|x|)^{-5}$, their total is
$O(\log T)$ throughout the window and
$O(\log T/c_T^2)$ at distance at least one from either endpoint. For
the latter estimate extract $(1+c_T|t-\gamma|)^{-2}\le c_T^{-2}$,
then sum the remaining cubic decay against the unit counts. The two
edge intervals have normalized length $2/T$. Their squared error
$O((\log T)^2/T)$ vanishes. This proves the first assertion.

For the fourth moment choose a nonnegative Schwartz test $H_0$ which
majorizes $\mathbf1_{[-1/2,1/2]}$ and has Fourier support contained in
$(-1/4,1/4)$. For example, take an even nonnegative smooth bump $g$
of integral one supported on $[-1/16,1/16]$ and put
$H_0=4|\widehat g|^2$. The full $H_0$ field dominates the truncated
one by positivity. Its gamma term is $O(1)$ on the extended physical
window $[T-1,2T+1]$. The contribution of prime powers $p^k$, $k\ge2$,
is bounded there even in absolute value: the squares cost
$O((\log T)^{-1}\sum_{p\le T^{1/8}}(\log p)/p)=O(1)$ and higher
powers cost $O(1)$. Let $B$ be the remaining prime polynomial. The
square $B^2$ has length at most $T^{1/2}$, and its squared
coefficient mass is at most $2(\sum|\beta_p|^2)^2=O(1)$ by unique
factorization, now with the lower cutoff removed. Equation
\eqref{eq:bilinear-dp} on the enlarged interval gives a bounded
fourth mean for $B$. Consequently the microscopic cell count
$M_j(v)=\sum_{T<\gamma\le2T}m_j(\gamma)\mathbf1_{|v-c_T\gamma|\le1/2}$
satisfies $V_T^{-1}\int_{\mathbb R}M_j(v)^4\,dv\ll1$: its support
is in the enlarged window. This use of a narrow test avoids a fourth
mean of a polynomial of bandwidth close to one.

Take any summable nonnegative envelope $w_n$, $n\in\mathbb Z$, with
$|K(x)|\le w_n$ for $|x-n|\le1/2$. Then
$|D_{j,K}(T,v)|\le\sum_n w_n M_j(v-n)$, and Minkowski's inequality
on the whole real line gives
\begin{equation}\label{eq:cell-envelope}
 V_T^{-1/4}\|D_{j,K}\|_{L^4(dv)}\ll\sum_n w_n .
\end{equation}
For Schwartz $K$ one may take $w_n\ll_K(1+|n|)^{-2}$. Restriction
to $(V_T,2V_T]$ gives the claimed fourth moment.
\end{proof}

\subsection{Taking the maximum under the weighted law}
Let $E_j(T)$ be the set where the actual normalized logarithm of
component $j$ strictly exceeds all the others. For every component
the normalization is $\sqrt{2/W}\log|L(1/2+iv/c_T,\chi_i)|$;
values at its finitely many zeros in the window can be assigned
arbitrarily for this statement. The weights $b_i$ enter the
subsequent blockwise strict dominance test.
\begin{theorem}[Component selection]\label{thm:selector}
For $K$ as in \eqref{eq:moment-energy}, and a real even nonnegative
Schwartz $H$ of integral one with Fourier support in $(-b,b)$,
$0<b<1$, one has
\begin{equation}\label{eq:trueweighted}
 \int_{E_j(T)}D_{j,K}(T,v)^2\,d\mu_T\to C_K/J,\qquad
 \int_{E_j(T)}D_{j,H}(T,v)\,d\mu_T\to 1/J.
\end{equation}
\end{theorem}
\begin{proof}
For Borel sets $B\subset\mathbb R^J$, define the finite measure
\[
  \lambda_{T,j}(B)=\int_{\{v:\,U(v)\in B\}}P_{j,K}(v)^2\,d\mu_T(v).
\]
Thus $\int Q\,d\lambda_{T,j}=\int Q(U)P_{j,K}^2\,d\mu_T$.
Each polynomial
moment converges to that of $C_K\gamma_J$ by Lemma~\ref{lem:primemixed}.
To justify weak convergence, the test $1+\sum x_i^2$ bounds the
total masses and the tails outside a ball. Every subsequential weak
limit has the prescribed moments: insert compact cutoffs for a given
polynomial and use a higher even moment to bound its discarded tail.
Every one-dimensional projection has the corresponding Gaussian moments multiplied by $C_K$. The constant test fixes the mass $C_K$. If it is zero the measures converge to zero. Otherwise divide the limiting measure by $C_K$. Its projected moments then determine the one-dimensional laws, since the Gaussian moment generating function is finite near the origin. The characteristic functions in every direction now determine the joint probability law.
The same argument with unit density gives the unweighted weak limit
$\gamma_J$.

We can replace $P_{j,K}^2$ by $D_{j,K}^2$ in the weighted law,
since Lemma~\ref{lem:fieldnorms} gives
\[
 \|D_{j,K}^2-P_{j,K}^2\|_1
 \le \|D_{j,K}-P_{j,K}\|_2
       (\|D_{j,K}-P_{j,K}\|_2+2\|P_{j,K}\|_2)=o(1),
\]
where the norms are taken with respect to $\mu_T$. Thus the two pushforwards differ by $o(1)$ in total variation, uniformly over their Borel test sets. For the count test
we work directly with the positive density $D_{j,H}$; its polynomial
moments differ from those for $P_{j,H}$ by at most
$\|Q(U)\|_2\|D_{j,H}-P_{j,H}\|_2=o(1)$.
The unweighted moment limit for $Q^2$ bounds the first factor. As
$d_H=1$, the count-weighted pushforward converges weakly to
$\gamma_J$. This argument allows the polynomial $P_{j,H}$ to take
either sign.

The strict winner cone $\{x:x_j>x_k\ (k\ne j)\}$ is a continuity
set for all three limiting measures: its boundary is contained in
the finite union of tie hyperplanes. Coordinate permutations and the
almost everywhere partition by the cones give mass $1/J$ under
$\gamma_J$. Applying weak convergence on this cone gives
\eqref{eq:trueweighted} with the short-vector winner in place of
$E_j(T)$. To pass to actual values take $\eta_T=W^{-1/16}$.
By the logarithmic approximation, the set where any normalized
logarithm differs from the proxy by more than $\eta_T$ has
$\mu_T$-measure $O(JW^{-5/16})$. On its complement disagreement
requires a pair of coordinates within $2\eta_T$. The measure of
this event tends to zero: bound it first by the probabilities in
fixed closed slabs of width $\delta$, then let $\delta\downarrow0$
in the Gaussian law. Hence the symmetric difference has measure
$o(1)$. Its energy loss is bounded by
$\|D_{j,K}\|_4^2\mu_T(\mathrm{difference})^{1/2}=o(1)$;
the count loss is at most
$\|D_{j,H}\|_2\mu_T(\mathrm{difference})^{1/2}$. This proves
both assertions. With $J=1$ the cone is the whole line and the
collection of tie slabs is empty.
\end{proof}

\section{Selecting intervals and counting pairs within them}\label{sec:blocks}

Write $c_T=(\log T)/(2\pi)$, $V=c_TT$ and $\Omega_T=(V,2V]$.
Thus $v=c_Tt$, and $d\mu_T=\mathbf1_{\Omega_T}\,dv/V$.
Let $Z_j$ be the finite multiset of $x=c_T\gamma$ for component zeros in the
open critical strip with $T<\gamma\le 2T$. Each point occurs with its
analytic multiplicity. Component GRH places every one on the line. Throughout
this section the field is
\[
 D_j[K](v)=\sum_{x\in Z_j}K(v-x).
\]
It is defined for every real $v$, even when we integrate only over $\Omega_T$.
Theorem~\ref{thm:selector} describes an integral over the heights
where the $j$th component dominates. To use the result for zero counting,
we must assign a single component to an entire interval and count its
individual zeros there. We first show that choosing whole intervals
changes the continuous integrals by $o(1)$ at fixed width. We then
compare the restricted field with the sum contributed by the zeros of each
interval, controlling the error at their endpoints.

\subsection{Selection of intervals}
Set $e=W^{-1/16}$ and $\tau=W^{-1/4}$. Fix $R>0$. Choose an offset
$0<u<R$ for which none of the points $V+u+iR$, $i\ge0$, is a component
zero ordinate in $Z_1\cup\cdots\cup Z_J$. This excludes countably many
offsets. Take the half-open cells $(V+u+iR,V+u+(i+1)R]$ with
$0\le i<\lfloor (V-R)/R\rfloor$. For large $T$ they lie in the window
and miss length at most $2R$. Let $\mathcal A_T$ consist of the union of the component
zeros and the sets $|Y_j-U_j|>e$ in the window. Let $\mathcal M_T$ consist of the
points where some two distinct $U_j$ differ by at most $8e$.

Discard a cell $I$ if at least one of the following holds:
\[
 |I\cap \mathcal A_T|>\tau,\qquad
 \max_j\operatorname{osc}_{\overline I} U_j>e,\qquad I\subset \mathcal M_T.
\]
On a retained cell choose a point of $I\setminus \mathcal M_T$ and let $w(I)$ be the
index of its largest proxy. Put
$\mathcal R_j=\bigcup_{I:\,w(I)=j} I$, the union being over retained
cells. Fix $j_0\in\{1,\ldots,J\}$ as a reference index; one
can assign it to cells outside the retained family to define the index
everywhere. Only retained cells contribute to any sum, and their maximizing
index will be unique. The regions depend on $R,T$ and the fixed family.

\begin{proposition}\label{prop:retained}
For each fixed $R>0$, the retained cells cover $(1-o(1))V$ units of
length, and $\mu_T(\mathcal R_j\mathbin{\triangle}E_j(T))=o(1)$ for every
$j$. For all sufficiently large $T$, each open subinterval of a retained
cell with normalized length greater than $\tau$ contains a point $v$
such that, at $s=1/2+i v/c_T$,
\[
 \sum_{k\ne w(I)}|b_kL(s,\chi_k)|<|b_{w(I)}L(s,\chi_{w(I)})|.
\]
The same index $w(I)$ works for every such subinterval.
\end{proposition}

\begin{proof}
The mean error of the normalized logarithm is $O(W^{-3/8})$ for each
component. Component zero sets in this window are finite. Markov's
inequality gives $|\mathcal A_T|/V\ll J W^{-5/16}$. The cells with
$|I\cap \mathcal A_T|>\tau$ therefore cost at most $O(RJ W^{-1/16})V$ in total
length. For the oscillation condition use
\[
 (\operatorname{osc}_{\overline I}U_j)^2\le R\int_I |U'_j(v)|^2\,dv,
 \qquad V^{-1}\int_{\Omega_T}|U'_j|^2\,dv\ll W^{-5/4}.
\]
Indeed, differentiation contributes $2\pi\log p/\log T$; applying the
Dirichlet-polynomial mean square to the short polynomial up to $X^2$ bounds
the diagonal by
$O(W^{-1}(\log X/\log T)^2)=O(W^{-5/4})$, using
$\sum_{p\le X^2}(\log p)^2/p\ll (\log X)^2$. The relative length of
these cells is $O(R^2J W^{-9/8})$. For the last condition, majorize
$\mu_T(\mathcal M_T)$ by a sum over the $J(J-1)$ ordered pairs. For every fixed
$\delta>0$, their bands of width $8e$ eventually lie inside the closed
bands of width $\delta$. Weak convergence bounds the limsup by the
corresponding Gaussian masses. Each difference of two distinct Gaussian
coordinates has a continuous density, so sending $\delta\downarrow0$
proves $\mu_T(\mathcal M_T)=o(1)$. These estimates sum because $J$ is fixed.

At the chosen point the proxy lead is greater than $8e$ over every
competitor. Oscillation moves each of two coordinates by at most $e$.
Throughout $I$ the lead therefore exceeds $6e$, so the maximizing index
is independent of the point chosen. Off $\mathcal A_T$ the lead in the actual
logarithms exceeds $4e$. This also gives the assertion about the symmetric
difference. Exponentiating the latter gap bounds every competing modulus by
the winning modulus times $\exp(-4e\sqrt{W/2})$. If
$B_0=\sum_k |b_k|$, then $B_0\exp(-4e\sqrt{W/2})<\min_j|b_j|$ for
all sufficiently large $T$. The winning modulus is positive off $\mathcal A_T$.
Every open interval of length greater than $\tau$ inside $I$ meets that
complement, proving strict dominance. For $J=1$ there are no pair bands
or competing terms and the same argument selects a nonzero value.
\end{proof}

\subsection{An envelope estimate uniform in height}
Use the all-line norm $\|G\|_{p,*}=(V^{-1}\int_{\mathbb R}|G|^p)^{1/p}$.
For $p=2,4$ and for all sufficiently large $T$,
\begin{equation}\label{eq:blk-envelope}
 \|D_j[K]\|_{p,*}\le b_{j,\mathrm{env}}\sum_{n\in\mathbb Z}w_n,
 \qquad
 |K(x)|\le w_n\quad (|x-n|\le1/2),\quad w_n\ge0 .
\end{equation}
Here $K$ is measurable, $w\in\ell^1$, and $b_{j,\mathrm{env}}$ and the height cutoff
are independent of both. To see this, put
$C_j(v)=D_j[\mathbf1_{[-1/2,1/2]}](v)$. Then
$|D_j[K](v)|\le\sum_n w_n C_j(v-n)$ by counting each occurrence in a
closed unit cell. Minkowski's inequality and translation invariance reduce
\eqref{eq:blk-envelope} to uniform bounds for $C_j$ on the whole line.

The proof of Lemma~\ref{lem:fieldnorms} gives the all-line fourth moment
using a nonnegative narrow Schwartz majorant $H_0=4|\widehat b|^2$,
for an even smooth probability bump $b$ supported on $[-1/16,1/16]$.
Since $C_j$ takes nonnegative integer values, $C_j,C_j^2\le C_j^4$.
This supplies both exponents in \eqref{eq:blk-envelope}, as well as
$\#Z_j/V=V^{-1}\int C_j\ll1$. For counting we henceforth use the
fixed nonnegative mass-one test $H_c=H_0/\int H_0$, whose Fourier
support lies in $(-1/4,1/4)$.

Consequently, for every fixed $R>0$, the integrals in
\eqref{eq:trueweighted} have the same limits when $E_j(T)$ is replaced
by $\mathcal R_j$. Indeed their differences are bounded by
$\|D_j[K]\|_{4,*}^2\mu_T(\mathcal R_j\triangle E_j(T))^{1/2}$
and $\|D_j[H_c]\|_{2,*}\mu_T(\mathcal R_j\triangle E_j(T))^{1/2}$,
respectively. Summing the square-field limits over the fixed family
therefore gives $\sum_j C_K/J=C_K$. The next step compares that integral
with pairs of zeros in the same retained interval.

\subsection{From a restricted field to the pairs within each interval}
For each retained $I$, let $X_I$ be the sorted list of normalized ordinates
of the selected component in $I$, with one entry per unit of analytic
multiplicity. Write $n=\sum_I|X_I|$, $B=\#\{I:I\text{ retained}\}$,
and
\[
 E_k=\sum_I\sum_{x,y\in X_I}k(x-y),
 \qquad
 d\nu_{T,R}(u)=\frac1V\sum_I
       \left|\sum_{x\in X_I}e^{2\pi iux}\right|^2\,du .
\]
The measure is positive because its density is a sum of squared absolute
values. This positivity will allow a smooth upper bound for a Fourier
transform to control the original pair energy.

\begin{theorem}[Mean square on a common family of intervals]\label{thm:budgets}
Let $g$ be real, even, and smooth with compact support in $(-1,1)$.
Put $K=\check g$ and
\[
 C_K=g(0)^2+\int_{-1}^1 |u|g(u)^2\,du .
\]
For every $\varepsilon>0$, for all sufficiently large $R$, and then for all
sufficiently large real $T$ depending on $R$, the same lists satisfy
\[
 \left|\frac nV-1\right|\le\varepsilon,\qquad
 \left|\int_{\mathbb R}g^2\,d\nu_{T,R}-C_K\right|\le\varepsilon,\qquad
 B/V\le\varepsilon .
\]
\end{theorem}
\begin{proof}
Choose a fixed $a<1$ with $\operatorname{supp}g\subset(-a,a)$.
For each $j$ consider the cells assigned to that component and let $M(v)$
be the indicator of their union. In the Euclidean space with one coordinate
for each of these cells, put $P(v)=e_I$ on $I$ and $P(v)=0$ off the union.
Define $\Gamma_K(t)=\int K(y)K(y+t)\,dy$. By Plancherel and evenness
$\Gamma_K=\check{(g^2)}$. For a single list, expanding the square gives
\[
 \int_{\mathbb R}\left|\sum_{x\in X_I}K(v-x)\right|^2dv
 =\sum_{x,y\in X_I}\Gamma_K(x-y)
 =\int_{\mathbb R}g(u)^2\left|\sum_{x\in X_I}e^{2\pi iux}\right|^2du .
\]
Thus the pair sum is nonnegative, even if the individual translate
inner products have either sign. Denote its sum over the cells assigned
to $j$ by $E_j^g$ and their total number of entries by $n_j$.
The separate unit vectors prevent cross terms between distinct cells.

For $G=M$ or $P$, compare applying $G$ at the zero with applying it at
the observation point. Their difference is
\[
 \Delta_{K,G}(v)=\sum_{x\in Z_j}K(v-x)(G(x)-G(v)).
\]
Split the sum at $|v-x|=L$. For the near part a nonzero difference requires
$v$ to be within $L$ of an endpoint, a set of length at most $4LB$.
The chosen half-open convention makes the cells disjoint, and the
chosen grid places no zero there. For the far part, put
$K_{>L}(y)=|K(y)|\mathbf1_{|y|>L}$. Pointwise the difference of two
values of $G$ has norm at most one for $M$ and at most $\sqrt2$ for $P$.

For $H_c$ and $M$, integrating the part tagged at each zero gives
$n_j$, since $\int H_c=1$. The part tagged at the observation point gives
the restricted field integral. As $B\le V/R$, Cauchy--Schwarz on the
near part yields
\[
 \left|\frac{n_j}{V}-\int_{\mathcal R_j}D_j[H_c]\,d\mu_T\right|
 \le\|D_j[H_c]\|_{2,*}(4L/R)^{1/2}
       +\frac{\# Z_j}{V}\int_{|y|>L}H_c(y)\,dy .
\]
Here $\# Z_j$ counts all occurrences. The tail identity follows from
positivity, integration on the whole line and translation invariance.

For $K$ and $P$, our interval identity gives
\[
 \left\|\sum_{x\in Z_j}K(\cdot-x)P(x)\right\|_{2,*}
     =\sqrt{E_j^g/V},\qquad
 \|D_j[K]P\|_{2,*}
     =\left(\int_{\mathcal R_j}D_j[K]^2\,d\mu_T\right)^{1/2}.
\]
The first norm must be taken on the entire real line: a translate whose
center is in a retained cell also has mass outside the cell and the window.
H\"older on the endpoint neighborhoods and \eqref{eq:blk-envelope}
on their complement give
\[
 \|\Delta_{K,P}\|_{2,*}
 \le\sqrt2\left\{\|D_j[|K|]\|_{4,*}(4L/R)^{1/4}
      +b_{j,\mathrm{env}}\!\sum_{|m|\ge L-1}w_m\right\}.
\]
The reverse triangle inequality bounds the absolute difference between the
two displayed norms by this same error. First take $L$ large to control
both tails; then take $R$ large to control the endpoint terms and $1/R$;
finally take $T$ large for this $R$ to apply the continuous limits
$1/J$ and $C_K/J$ above. We obtain $n_j/V$ arbitrarily close to $1/J$
and $\sqrt{E_j^g/V}$ arbitrarily close to $\sqrt{C_K/J}$.
Squaring is legitimate: a square-root error at most $\delta$ gives cost
error at most $\delta(2\sqrt{C_K/J}+\delta)$, also when $C_K=0$.
Choose both errors so that the count and cost errors for each $j$ are
at most $\varepsilon/J$. At each stage the maximum of the finitely many
thresholds works for all $j$. Summation proves the assertion.
\end{proof}

\section{From the selected ordinates to simple zeros of the sum}\label{rect:section}

The selection so far tells us where one summand dominates on the critical
line. A change of sign there forces a zero of odd order, which could have
order three. To obtain order one, we shall enclose a single zero of the
dominant summand in a narrow rectangle. The comparison must hold at
\emph{every} point of its boundary. The rectangle will force a simple zero
of the sum somewhere inside it, even though the sum need not vanish at the
ordinate of the original zero.

Throughout this section $k$ is continuous and nonnegative on $\mathbb R$,
with $k(0)=1$. Suppose that for every $\delta>0$ there is a fixed $R>0$
such that at all sufficiently large real $T$ the original retained intervals
of width $R$ satisfy
\begin{equation}\label{rect:input}
 n\ge(1-\delta)V_T,\qquad E\le(C+\delta)V_T,\qquad B\le\delta V_T .
\end{equation}
Here $n$ counts all entries of their lists of normalized ordinates, $E$
sums $k(x-y)$ over all ordered pairs of entries in each list, and $B$ counts
intervals. The reference index $j_0$ of Theorem~\ref{thm:transfer} is fixed throughout. We
first show that a further deletion of whole intervals can ensure the
complex comparison without materially reducing $n$.

\subsection{Variation on the shifted line}
For the shifted line, write $s_u(t)=1/2+u+it$ and set
\[
 Y_j^+(v)=\sqrt{2/W}\log|L(s_h(v/c_T),\chi_j)|,
 \qquad h=1/\ell,\quad \ell=\log X .
\] For large $T$, $0<h<1/2$ and component
GRH gives nonvanishing on this line. On $\Omega_T=(V_T,2V_T]$ we claim
\begin{equation}\label{rect:shift}
 \frac1{V_T}\int_{\Omega_T}|Y_j^+-U_j|\,dv\ll W^{-3/8},
 \qquad
 \frac1{V_T}\int_{\Omega_T}|(Y_j^+)'|\,dv\ll W^{-1/2}.
\end{equation}
All implied constants may depend on the fixed family. For the first
estimate use the shifted Selberg approximation \eqref{eq:selbergpaper}.
The coefficients of the logarithm polynomial at proper prime powers
$p^m$ have moduli at most $1/(mp^{m/2})$ and hence bounded squared sum.
The length is $X^2=T^{o(1)}$. The mean-square inequality, followed by
Cauchy--Schwarz, gives a bounded first moment for their contribution
before multiplication by $\sqrt{2/W}$. The Selberg error before
normalization is $O(\log T/\ell)=O(W^{1/8})$.

For the second estimate, let $\mathcal L_j=L'/L(\cdot,\chi_j)$. We need control of
its imaginary part as well as its real part. Apply the complex identity
\eqref{eq:selbergderpaper} at $s_h(t)$. Write $\mathcal P_j(s)$ for the tapered
sum $\sum_{n\le X^2}\Lambda(n)\chi_j(n)w_X(n)n^{-s}$ on its left. In
the sum on the right, GRH puts $\rho=1/2+i\gamma$. Since
$|X^{\rho-s_h}-X^{2(\rho-s_h)}|\le2$, each occurrence contributes at
most $2/[\ell(h^2+(t-\gamma)^2)]$. There are $O_q(T\log T)$
occurrences with $|\gamma|\le3T$ by the component zero count. Integrating
over the whole real axis bounds the integral of each Cauchy kernel by
$\pi/h$. For $|\gamma|>3T$ and $T\le t\le2T$, use
$|t-\gamma|\ge|\gamma|/3$ and
$\sum_\rho m(\rho)/(1+\gamma^2)<\infty$. The trivial-zero series is
$O(1/\ell)$: with $w_n=-2n-\kappa-s_h(t)$, one has
$|X^{w_n}-X^{2w_n}|\le X^{-1/2}+X^{-1}\le2$ for $X\ge1$, and
$|w_n|\ge2n+1/2$. The sum of $(2n+1/2)^{-2}$ converges, so this bounds
the entire series in \eqref{eq:selbergderpaper}. Thus
\[
 \frac1T\int_T^{2T}|\mathcal L_j(s_h(t))+\mathcal P_j(s_h(t))|\,dt
 \ll \frac{\log T}{h\ell}+\frac1\ell \ll \log T .
\]
None of these estimates discards multiplicities. Put $N=\lfloor X^2\rfloor$.
The squared sum of the coefficients of $\mathcal P_j(s_h(t))$ as a polynomial
in $n^{-it}$ is at most
$\sum_{n\le N}\Lambda(n)^2/n\ll(\log N)^2$. Indeed
$\Lambda(n)\le\log N$ and $\sum_{p\le N}(\log p)/p\ll\log N$, while
$\sum_{m\ge2,p}(\log p)/p^m<\infty$. Integration of its squared modulus
costs at most $1+O(N\log(2N)/T)$ times the squared coefficient sum in
the height mean. Consequently $\mathcal P_j$ has first absolute moment $O(\ell)$,
and $\mathcal L_j(s_h(t))$ has first absolute moment $O(\log T)$.
Differentiating $\tfrac12\log|L|^2$ in $t$ gives
$\Re(i\mathcal L_j)=-\Im \mathcal L_j$. In normalized height the derivative acquires a
factor $\sqrt{2/W}/c_T$. Since $\log T/c_T=2\pi$, this proves the
second bound in \eqref{rect:shift}. The shifted logarithm is continuously
differentiable throughout the window.

\subsection{The cost of deleting whole intervals}
Write $e=W^{-1/16}$ and $\tau=W^{-1/4}$. Keep an originally retained
interval $I$ in the new collection if there is a point $v_0\in I$ at
which $|Y_j^+(v_0)-U_j(v_0)|\le e/4$ for \emph{all} $j$, and if
$\int_I|(Y_j^+)'|\le e/4$ for every $j$. In a cell failing the first
test the integral of $\sum_j|Y_j^+-U_j|$ is at least $Re/4$.
Failure of the second test consumes at least $e/4$ of the integrated
sum of absolute derivatives. Disjointness and \eqref{rect:shift}
therefore bound the number $D_{\rm del}$ of deleted intervals by
\[
 D_{\rm del}/V_T\ll R^{-1} W^{-5/16}+W^{-7/16}.
\]
For each surviving interval $I$, the original oscillation estimate
$\operatorname{osc}_{\bar I}U_j\le e$ and the fundamental theorem of
calculus starting at $v_0$ give
\begin{equation}\label{rect:pointwise}
 |Y_j^+(v)-U_j(v)|\le 3e/2\qquad(v\in\bar I,\ 1\le j\le J).
\end{equation}
The extension to the endpoints follows from continuity.

A small number of deleted intervals might contain many zeros. Choose
$\lambda>0$ such that $k(z)\ge1/2$ for $|z|\le\lambda$ and subdivide
each interval of width $R$ into $M_R=\max(1,\lceil R/\lambda\rceil)$
half-open intervals. If their populations are $a_1,\ldots,a_{M_R}$,
then the cost of the original interval is at least
$\tfrac12\sum_s a_s^2\ge n_I^2/(2M_R)$. All omitted ordered pairs have
nonnegative cost. Another application of Cauchy--Schwarz gives
\[
 n_{\rm lost}^2\le D_{\rm del}\sum_{I\ \mathrm{deleted}} n_I^2\le 2D_{\rm del} M_R E.
\]
For the fixed $R$ supplied by \eqref{rect:input}, we obtain $n_{\rm lost}=o(V_T)$.
In particular, given $\varepsilon>0$, applying \eqref{rect:input} first
with $\delta=\varepsilon/2$, the surviving populations, costs and number
of intervals satisfy, eventually,
\begin{equation}\label{rect:surv}
 n'\ge(1-\varepsilon)V_T,\quad E'\le(C+\varepsilon)V_T,\quad
 B'\le\varepsilon V_T .
\end{equation}
Each list and its selected component are exactly those of the original
interval. Deletion removed entire pair matrices.

\subsection{Consecutive groups and separating heights}
In each surviving list arrange all entries in nondecreasing order and
start a new group whenever the gap between successive entries exceeds
$\tau$. Let $s_1$ be the number of groups containing just one entry.
Put $\eta_T=\sup_{|z|\le\tau}|1-k(z)|$; continuity gives
$\eta_T\to0$. Every diagonal entry costs one. A group of $m\ge2$ entries
provides $2(m-1)\ge m$ distinct ordered off-diagonal adjacent pairs,
each costing at least $1-\eta_T$. Distinctness here refers to the
\emph{indices}, so that two equal ordinates are still charged. For
$\eta_T<1$, nonnegativity of all remaining costs yields
\begin{align}
 E'&\ge n'+(1-\eta_T)(n'-s_1),\nonumber\\
 s_1&\ge 2n'-E'-\frac{\eta_T}{1-\eta_T}(E'-n'). \label{rect:single}
\end{align}
Discard the first and last groups of each list. This removes at most
$2B'$ one-entry groups, including lists with fewer than two groups.

Each remaining one-entry group has a gap longer than $\tau$ on each
side. Recall that the original exception set $\mathcal A_T$ contains every
component zero ordinate in the window and every point where some
central logarithm differs from its proxy by more than $e$.
The original retention rule ensures $|I\cap \mathcal A_T|\le\tau$. Thus each
open separating gap contains a point outside $\mathcal A_T$. In each list choose
\emph{one point per gap} and use it for both neighboring groups. For
a one-entry interior group let $t_-<t_+$ be the two chosen ordinates
in physical units, obtained by dividing by $c_T$. The open intervals
$(t_-,t_+)$ obtained this way have disjoint interiors, even when
two groups share a chosen endpoint. Groups in distinct cells also
have disjoint open height intervals. Between $t_-$ and $t_+$ there
is exactly one entry, and its multiplicity in the original component
is one. A repeated ordinate could not have formed a one-entry group.

\subsection{Comparison on the four sides}
Write $w=w(I)$ for the index of the dominant component. With common
parity $\kappa$, set
\[
 A_0(s)=(q/\pi)^{(s+\kappa)/2}\Gamma((s+\kappa)/2),\qquad
 G_j(s)=b_j e^{i\theta_j}A_0(s)L(s,\chi_j),\qquad G=\sum_jG_j=A_0F .
\]
The factor $A_0$ is holomorphic and nonzero at positive heights. The
functional equation and conjugation of the Dirichlet series give
$G_j(1-\bar s)=\overline{G_j(s)}$, since
$e^{2i\theta_j}=\overline{\epsilon_j}$ and $b_j$ is real. Summing
gives the same reflection law for $G$. This reflection preserves the
height for each character, including a nonreal character.

Consider the closed rectangle $|\Re s-1/2|\le h$,
$t_-\le\Im s\le t_+$. Put $M=e\sqrt{W/2}$. On the entire right
vertical side the proxy gap $U_w-U_j>6e$ and \eqref{rect:pointwise}
give $Y_w^+-Y_j^+>3e$ for $j\ne w$. Exponentiating gives
$|L(s,\chi_j)|/|L(s,\chi_w)|<e^{-3M}$. The denominator is
nonzero there by GRH.

On the horizontal sides take $t=t_-$ or $t=t_+$. Since $c_Tt\notin \mathcal A_T$,
all central values are nonzero and
$Y_w(c_Tt)-Y_j^+(c_Tt)>6e-e-3e/2=7e/2$. To carry the comparison
from these two lines to every intermediate abscissa, use the
Hadamard product in its symmetric form:
\[
 \log\frac{|A_0(s_u(t))L(s_u(t),\chi_j)|}
                {|A_0(s_0(t))L(s_0(t),\chi_j)|}
 =\frac12\sum_{\rho=1/2+i\gamma}m_j(\rho)
              \log\!\left(1+\frac{u^2}{(t-\gamma)^2}\right).
\]
Indeed the symmetric difference at $s_{\pm u}(t)$ cancels the linear
exponential terms in the genus-one product, and reflection equates the
two outer moduli, as in the proof of \eqref{eq:shiftpaper}.
Termwise comparison shows that each completed modulus increases
weakly on $0\le u\le h$. Meanwhile Stirling's formula on this segment
gives $|\log|A_0(s_h)|-\log|A_0(s_0)||\ll_q h\log T
=O_q(W^{1/8})\le M$ eventually, since $M=W^{7/16}/\sqrt{2}$.
Consequently, for $0\le u\le h$ and $j\ne w$,
\[
 \frac{|G_j(s_u)|}{|G_w(s_u)|}
 \le \frac{|G_j(s_h)|}{|G_w(s_0)|}
 \le \frac{|b_j|}{|b_w|}\exp(-2M).
\]
In this comparison the smaller numerator is bounded by its outer value
and the larger denominator by its central value. No monotonicity of a
ratio of two functions is needed. The same final bound holds on the
right vertical side because the common factor there cancels.

Choose $T$ so large that
$e^{-2M}\sum_j|b_j|<\min_j |b_j|$. This single choice works for all
intervals and all their chosen heights, since the family is fixed.
Reflection supplies the left halves of the horizontal segments and
the whole left vertical side. On all four sides, including the corners,
\begin{equation}\label{rect:boundary}
 |G-G_w|\le\sum_{j\ne w}|G_j|<|G_w|.
\end{equation}
When $J=1$ the sum on the left is empty. The shifted nonvanishing,
nonvanishing at the chosen central heights and the horizontal modulus
comparison still ensure $|G_w|>0$ everywhere on the boundary.

For large $T$ the rectangle lies in the open critical strip.
By component GRH, every interior zero of its dominant component lies on
the line, and its full list between $t_-$ and $t_+$ has exactly one
entry. Thus $G_w$ has total zero multiplicity one in the rectangle.
Rouch\'e's theorem applied to \eqref{rect:boundary} gives the same total
for $G$. Equivalently, on the boundary $G/G_w$ takes values in
$|z-1|<1$, so its principal logarithm has zero net increment and the
argument principle equates the two multiplicity sums. The quotient may
have poles inside. If the unique zero of $G$ were off the critical
line, its reflection would give a second zero in the same open
rectangle. The zero therefore lies on the line and has order exactly
one. The analytic nonzero factor $A_0$ preserves its order in $F$.

Disjointness of the open height intervals assigns distinct simple
locations of $F$ to distinct interior one-entry groups. Their ordinates
all lie in $(T,2T]$. By \eqref{rect:single} and \eqref{rect:surv},
\begin{equation}\label{rect:dyadic}
 \frac{S_F(2T)-S_F(T)}{V_T}
 \ge 2-C-5\varepsilon-\frac{\eta_T}{1-\eta_T}(C+\varepsilon).
\end{equation}
Here the five errors come from twice the population error, once the
energy error and twice the number of intervals. A fixed positive
separation between consecutive zeros is unnecessary: only the gaps
larger than the shrinking $\tau$ have entered the rectangle construction.

\subsection{The denominator and the passage to all real heights}\label{rect:denom}
To turn \eqref{rect:dyadic} into a proportion we need an upper bound for
the number of zeros of $F$ itself. Write $a(n)=\sum_j b_j
e^{i\theta_j}\chi_j(n)$. This bounded periodic sequence has mean zero
and is nonzero by character orthogonality on the units modulo $q$.
Let $n_0$ be its first nonzero index. For $\sigma$ sufficiently large,
dominated convergence in the absolutely convergent tail gives
$\sum_{n>n_0}|a(n)|(n_0/n)^\sigma\le |a(n_0)|/4$.
Thus $|F(\sigma+it)|\ge 3|a(n_0)|n_0^{-\sigma}/4$ on $\sigma\ge b$
for a fixed $b>1$. The sum $F$ is entire by nonprincipality, and
reflection gives zero-freeness for $\sigma\le1-b$ at positive heights.
This proves that a containing strip exists, that $F$ is not identically
zero, and that all counts at finite height in bounded strips are finite.

We give the denominator estimate with its leading constant. On every
bounded range of $\sigma$ one has
\begin{equation}\label{rect:growth}
 |F(\sigma+it)|\ll (1+|t|)^{4+\max(0,-\sigma)} .
\end{equation}
To see how the slope of the exponent is controlled, put $a_0=a$ and
construct bounded periodic primitives $a_{j+1}$ of mean zero by
subtracting the period mean from the partial sums of $a_j$ starting
at zero. Then $a_{j+1}(n)-a_{j+1}(n-1)=a_j(n)$ for $n\ge1$.
For $f_s(n)=n^{-s}$ and $\Delta f(n)=f(n)-f(n+1)$, summation by parts
on $\Re s>1$ gives
\[
 F(s)=-\sum_{j=0}^{m-1}a_{j+1}(0)\Delta^jf_s(1)
       +\sum_{n\ge1}a_m(n)\Delta^m f_s(n).
\]
The $m$-th difference equals $(s)_m\int_{[0,1]^m}
(n+v_1+\cdots+v_m)^{-s-m}\,d\mathbf v$,
where $(s)_m=s(s+1)\cdots(s+m-1)$. This continues the identity to
$\sigma+m>1$ by locally uniform convergence. Choose
$m=3+\lceil\max(0,-\sigma)\rceil$. The series is then bounded by
$O((1+|t|)^m\sum n^{-2})$; there are finitely many $m$ to consider on
each bounded range of $\sigma$. The boundary differences are finite linear combinations of
$(1+u)^{-s}$ with nonnegative integer $u$ and so are bounded
there. This proves \eqref{rect:growth}.

Fix a strip $(l,r)$ containing the line, choose $c\ge\max(b,r)$ and put
$d_{\rm strip}=c-l$. Apply Jensen's formula in the disk of radius $U>d_{\rm strip}$ centered
at $c+it$. The central value is bounded below independently of $t$.
Since $c>0$, the circular average of $\max(0,-\Re s)$ is at most
$U/\pi$. By \eqref{rect:growth} the Jensen sum over zeros in the disk,
with weights $\log(U/|c+it-\rho|)$ and multiplicities, is at most
$O_{c,U}(1)+(4+U/\pi)\log(1+|t|+U)$. Boundary zeros have weight zero,
by the limiting form of Jensen's formula. Integrate in $t$ from
$-(U-d_{\rm strip})$ to $H+U-d_{\rm strip}$. For each zero $\rho=\beta+i\gamma$ under
consideration, the full range $|t-\gamma|\le U-d_{\rm strip}$ is included and
$|c+it-\rho|\le d_{\rm strip}+|t-\gamma|$. Its integrated weight per occurrence
is at least
\[
 2\int_0^{U-d_{\rm strip}}\log\frac{U}{d_{\rm strip}+y}\,dy=2\{U-d_{\rm strip}-d_{\rm strip}\log(U/d_{\rm strip})\}.
\]
All other contributions are nonnegative. Divide the integrated bound
by $H\log H$ and let $H\to\infty$ with $U$ fixed to obtain
\[
 \limsup_{H\to\infty}\frac{N_F(H;l,r)}{V_H}
 \le \frac{4\pi+U}{U-d_{\rm strip}-d_{\rm strip}\log(U/d_{\rm strip})} .
\]
Letting $U\to\infty$ gives one. The count here includes zeros of the
actual combination, with their analytic multiplicities.

Suppose first that $2-C>0$. For any $0<y<2-C$, choose $\varepsilon$
small and the associated fixed $R$ in \eqref{rect:surv}. As
$\eta_T\to0$, \eqref{rect:dyadic} gives $S_F(2T)-S_F(T)\ge yV_T$
for every sufficiently large real $T$. At a fixed integer $m\ge1$,
apply the inequality at $T=2^{-i}H$, $1\le i\le m$. After telescoping,
$S_F(H)\ge y\sum_{i=1}^{m} V_{H/2^i}$. Each summand divided by
$V_H$ tends to $2^{-i}$, so the lower limit of $S_F(H)/V_H$ is at least
$y(1-2^{-m})$. Send $m$ to infinity and then $y$ to $2-C$. In
particular, eventually $N_F(H;l,r)\ge S_F(H)>0$.
For $\delta>0$ the denominator upper bound just proved gives
$N_F(H;l,r)\le(1+\delta)V_H$ eventually. Division and then
$\delta\downarrow0$ prove
\[
 \liminf_{H\to\infty}\frac{S_F(H)}{N_F(H;l,r)}\ge 2-C .
\]
If $2-C\le0$, nonnegativity of the ratio suffices, with value zero
assigned when both counts vanish. Eventual positivity in every
admissible strip also follows by applying the positive cosine bound
below to the same family.

\section{From a spectral test to a pair kernel}\label{ker:spectrum}

The counting argument uses a nonnegative function of the distance between two
occurrences. What the mean-square theorem computes is an integral against a
nonnegative measure in the Fourier variable. These two positivity statements
play different roles. To relate them, denote by $X_I$ the list of normalized
ordinates in a retained interval, and put
\[
 d\nu_{T,R}(u)=V^{-1}\sum_I\left|\sum_{x\in X_I}e^{2\pi iux}\right|^2du,
 \qquad \mathcal L(w)=w(0)+\int_{-1}^1 |u|w(u)\,du .
\]
If $w$ is an integrable real even function and $k=\check w$, expansion of
the squared modulus and Fourier inversion give the finite identity
\begin{equation}\label{ker:row}
 V^{-1}\sum_I\sum_{x,y\in X_I} k(x-y)=\int_{\mathbb R} w\,d\nu_{T,R}.
\end{equation}
Indeed, each ordered pair contributes the character at $x-y$, including
the equal-ordinate pairs with different indices. Integration term by term
is permitted since each list is finite and $w\in L^1$. A pointwise
majorant for $w$ thus bounds the energy of precisely these lists.

Theorem~\ref{thm:budgets} identifies the limiting integral of $g^2$ as
$\mathcal L(g^2)$ for $g$ real, even and smooth with support compactly
contained in $(-1,1)$. This two-sided conclusion has a useful consequence.
Given a real even test $w\in C_c^\infty((-1,1))$, choose a real even smooth
cutoff $\beta$, also supported inside $(-1,1)$, equal to one on
$\operatorname{supp}w$. Then
$w=((\beta+w)/2)^2-((\beta-w)/2)^2$. Apply the two-sided square estimate
to the two tests, intersecting their eventual ranges of $R$ and then, for
each fixed $R$, of $T$. Subtraction gives the signed test law with limit
$\mathcal L(w)$. It is the upper estimate for a single square, however,
that lets us use a test whose spectrum extends beyond the unit band.

\begin{proposition}\label{ker:major}
Let $h$ be real, even, nonnegative and Schwartz, with $h(0)=1$. Suppose
$w=\widehat h$ is nonnegative on $[-1,1]$ and nonpositive for $|u|\ge1$.
Under the hypotheses on the family,
$\rho_F(l,r)\ge 2-\mathcal L(w)$.
\end{proposition}
\begin{proof}
Fix $0<a<b<1$. The dilation $h_a(x)=h(ax)$ has spectrum
$w_a(u)=a^{-1}w(u/a)$. Its positive part is supported on $[-a,a]$.
A direct square root of this part can fail to be smooth at its zeros.
Choose $0\le\beta\le1$ smooth and even, equal to one on $[-a,a]$ and
supported compactly in $(-b,b)$. For $\eta>0$ put
\[
 r_\eta(y)=\tfrac12(y+\sqrt{y^2+\eta^2}),\qquad
 g_\eta(u)=\beta(u)\sqrt{r_\eta(w_a(u))}.
\]
The inner square root has strictly positive argument, and $r_\eta>0$.
Since $|y|\le\sqrt{y^2+\eta^2}\le |y|+\eta$, one has
$w_a\le g_\eta^2\le (w_a)_++\eta/2$ everywhere. The first inequality
uses $\beta=1$ on the positive band and $w_a\le0$ outside it.
Including the atom at zero, the cost of the majorant is at most
\[
 \mathcal L(g_\eta^2)\le C_a+\eta,
 \qquad C_a=a^{-1}w(0)+a\int_{-1}^1|u|w(u)\,du .
\]
Here $\int_{-1}^1|u|\,du=1$. For any prescribed error, first fix
$\eta$ and the tolerances in Theorem~\ref{thm:budgets} sufficiently small.
Choose one sufficiently large width $R$. At this width and all sufficiently
large real heights, \eqref{ker:row} gives the required upper bound for
the energy of $h_a$, while both the count and the number of intervals are
those of Theorem~\ref{thm:budgets}. Thus Theorem~\ref{thm:transfer} applies
to the physical kernel $h_a$, with cost $C_a$. Its conclusion holds for
each fixed $a$, so passage to $a\uparrow1$ gives the assertion.
\end{proof}

\subsection{The cosine test}\label{ker:cosine}
The cosine profile of Montgomery and Taylor~\cite{MT}, based on
Montgomery's pair-correlation framework~\cite{Mon} (see also Cheer and
Goldston~\cite{CG}), provides a first illustration in which the two parts
of the cost can be evaluated together. Set
$I_0=[-1/2,1/2]$, $\omega_0=\sqrt2$, and
$f(u)=c\cos(\omega_0 u)\mathbf1_{I_0}(u)$, where $c=\omega_0/(2\sin(\omega_0/2))$ gives
$\int f=1$. At bandwidth $a<1$ write
\[
 f_a=a^{-1}f(\cdot/a),\quad Q_a=f_a*f_a,\quad
 K_a=(\sqrt{Q_a})^\vee,\quad h_a=|\check f_a|^2 .
\]
The function $h_a$ is nonnegative, equals one at zero, and has transform
$Q_a$. In particular the Gram identity for translates of $K_a$ gives
exactly the pair sum with kernel $h_a$. To see why the weighted limit
applies despite the nonsmooth endpoints of $\sqrt{Q_a}$, put
$\omega=\omega_0/a$ and $d_a=c/a$. Integration of the product of the two
cosines yields, for $0\le u\le a$,
\[
 Q_a(u)=\tfrac12 d_a^2(a-u)
 \left[\cos(\omega u)+
 \frac{\sin(\omega(a-u))}{\omega(a-u)}\right].
\]
The quotient is defined to be one when its argument is zero. The bracket is positive and smooth up to both
endpoints, since $\omega_0<\pi/2$. Hence $g_a=\sqrt{Q_a}$ on $[0,a]$ is a smooth
factor times $\sqrt{a-u}$. Its first two derivatives in the interior
are $O_a((a-u)^{-1/2})$ and $O_a((a-u)^{-3/2})$.
For $\lambda=2\pi|v|$ large, cut the cosine integral for $K_a(v)$ at
$a-\lambda^{-1}$. The remaining tip is $O_a(\lambda^{-3/2})$. Two
integrations by parts on the first piece give the same bound: the first
boundary term is $O_a(\lambda^{-1}\sqrt{\lambda^{-1}})$ (the sine vanishes
at zero), and the second terms are
$O_a(\lambda^{-2}(1+\sqrt\lambda))$. Thus
$|K_a(v)|\ll_a (1+|v|)^{-3/2}$.

Convolving $g_a$ with an even smooth probability bump $\psi_\nu$ supported
on $[-\nu,\nu]$ gives a smooth strict-band spectrum if $a+\nu<1$.
Its inverse is $K_a\check\psi_\nu$. On the unit cell about $m\in\mathbb Z$
the difference from $K_a$ is bounded by
\[
 O_a((1+|m|)^{-3/2})\min\{2,2\pi\nu(|m|+1)\}.
\]
The sum of these bounds tends to zero. By \eqref{eq:blk-envelope} the
resulting field error tends to zero in the normalized all-line $L^2$
and $L^4$ norms, uniformly at large heights. The localized row vectors
obey the same bound in $L^2$: pointwise the norm of the error vector is
at most the sum of the absolute errors over all occurrences of that
component, since each occurrence has at most one unit coordinate.
The Gram identity and Cauchy--Schwarz now pass the smooth-square cost to
$K_a$; first choose $\nu$ for the prescribed accuracy and then use the
common array at a fixed sufficiently large $R$. The spectral costs converge
by uniform convergence on a common compact band. This supplies the energy
cost $\mathcal L(Q_a)$ together with the other two inequalities for
Theorem~\ref{thm:transfer}.

Writing $I_2=\int_{I_0} f^2$ and $I_{\rm pair}=\iint_{I_0^2}|x-y|f(x)f(y)\,dx\,dy$ gives
$\mathcal L(Q_a)=I_2/a+aI_{\rm pair}$ by substitution and evenness. If
$p(x)=\int_{I_0} |x-y|f(y)\,dy$, then $p''=2f$ on the interior of $I_0$ while
$f''=-2f$. The even affine function $p+f$ is constant on $I_0$. Evaluation
from the interior at $1/2$ gives $1/2+\cot(1/\sqrt2)/\sqrt2$.
Multiplication by $f$ and integration evaluate $I_2+I_{\rm pair}$, proving
Corollary~\ref{cor:cos} upon letting $a\uparrow1$.

\subsection{An independent lower-degree Gaussian witness}\label{ker:gaussian}
A kernel can have negative spectrum outside the unit band and still be
nonnegative in the variable that measures the separation of two zeros.
This freedom is what improves the cosine bound. We construct the kernel
by prescribing a sign change in the frequency variable and verifying
positivity of its Fourier transform on the entire real line.

For a polynomial $p$ write $W[p](x)=p(2\pi x^2)e^{-\pi x^2}$. Put
$L_n=L_n^{(-1/2)}$, so that
\[
 L_n(t)=\sum_{j=0}^n\frac{(-1)^j}{j!}\binom{n-1/2}{n-j}t^j .
\]
The transform of $W[L_n]$ equals $(-1)^nW[L_n]$ with our Fourier
convention. Indeed, the binomial series sums the generating function
$\sum L_n(t)z^n=(1-z)^{-1/2}\exp[-tz/(1-z)]$.
After multiplication by $e^{-\pi x^2}$ the Gaussian in $x$ has parameter
$(1+z)/(1-z)$. Taking its transform gives
\[
 (1+z)^{-1/2}\exp[-\pi y^2(1-z)/(1+z)],
\]
the same generating function at $-z$. On a small circle about zero the
real part of the parameter has a positive lower bound, so Cauchy's
coefficient integral can be interchanged with the Fourier integral.
This proves the identity in every degree.

Use the 49 integers $A_n$ in the numerical supplement
(\path{data/gaussian_candidate_m48.json}, field
\path{P_laguerre_numerators}), and define
\[
 \begin{aligned}
 R_g&=12, & P&=10^{-24}\sum_{n=0}^{48} A_nL_n,\\
 F_g(t)&=(R_g-t)P(t)=\sum_{n=0}^{49}b_nL_n(t),&
 Q&=\sum_{n=0}^{49}(-1)^n b_n L_n .
 \end{aligned}
\]
Thus $\widehat{W[F_g]}=W[Q]$. In computing the $b_n$ one uses
\[
 (R_g-t)L_n=(R_g-2n-\tfrac12)L_n+(n+1)L_{n+1}
                         +(n-\tfrac12)L_{n-1},
\]
omitting the last term for $n=0$. The recurrence follows by substitution
of the displayed coefficients of $L_n$. There is also a separate check
on the monomial coefficients that supplies the Fourier identity in the
formal numerical proof. If $\widehat{W[p]}=W[q]$, differentiating the
Fourier integral twice gives $\widehat{W[tp]}=W[\mathcal Bq]$, where
\[
 \mathcal Bq=(1-t)q+(4t-2)q'-4tq''.
\]
Indeed, $W[tp]=2\pi x^2W[p]$, and the transform of $2\pi x^2 W[p]$ is
$-(2\pi)^{-1}(W[q])''$. The differentiation is justified by integrable
polynomial multiples of the Gaussian. Read the coefficients of $F_g$
from highest to lowest, starting with $q=0$ and updating $q\mapsto c+\mathcal
Bq$ for the next coefficient $c$. By the identity just proved this is
Horner evaluation of the transform. Equality of the resulting rational
coefficient list with $Q$ verifies the transform for this witness.

We give the details of the sign and cost checks because a small pointwise
error at a large argument would invalidate the use of a kernel in
Theorem~\ref{thm:transfer}. On $[0,M]$ a polynomial $p=\sum c_jt^j$ of
degree $n$ has Bernstein coefficients
\[
 d_i=\sum_{j=0}^i c_jM^j\binom ij/\binom nj\quad(0\le i\le n).
\]
The identity follows on expanding $y^j$ in the Bernstein basis at $y=t/M$.
The basis functions $\binom ni y^i(1-y)^{n-i}$ are nonnegative and
sum to one; positive coefficients therefore prove strict positivity
including the endpoints. Bisect any interval failing the coefficient
test, obtaining its two child coefficient lists from successive pairwise
averages (de Casteljau subdivision). These are coefficient identities
over the rationals. For $M=256$ the lists for $P,Q$ have positive
coefficients on 46 and 84 final intervals, respectively. Their degrees
are 48 and 49. For both polynomials the coefficients after the translation
$t=256+u$ are nonnegative and the constant term is positive. The finite
checks, including the cover by adjacent intervals, prove $P(t),Q(t)>0$
for every $t\ge0$. The coefficient input and the integer or rational
comparisons for this proof are included with the paper.

Let $r_g=\sqrt{R_g/(2\pi)}$ and define
\[
 h(x)=W[Q](x/r_g)/Q(0),\qquad
 w(u)=\widehat h(u)=r_g F_g(R_gu^2)e^{-R_gu^2/2}/Q(0).
\]
The latter equality follows by even Fourier inversion and positive
dilation. Thus $h(0)=1$, $h>0$, and $w$ changes sign exactly at
$|u|=1$. Evenness and the substitution $t=R_g u^2$ give
\begin{equation}\label{ker:cost}
 \mathcal L(w)=
 \frac{R_gF_g(0)+\int_0^{R_g} F_g(t)e^{-t/2}\,dt}
 {\sqrt{2\pi R_g}\,Q(0)} .
\end{equation}
In particular the zero-frequency term and the weighted integral have
different scaling factors before their denominators are combined.

Here are short rational checks of the strict inequality in
\eqref{ker:cost}. Write $F_g=\sum_{j=0}^{49} c_jt^j$. Set $H_{50}=0$ and
$H_j=2(c_j+(j+1)H_{j+1})$ working down to $j=0$. For the polynomial
$H(t)=\sum H_jt^j$ this means $H-2H'=2F_g$; hence the integral is
$H(0)-e^{-6}H(12)$. The recorded coefficients give $H(12)<0$ and
$12F_g(0)+H(0)>0$. All decimals in the following comparison denote
rationals. The alternating arctangent series in
$\pi=16\arctan(1/5)-4\arctan(1/239)$, truncated after eight and three
terms respectively, gives $\pi>3.14159265$. Also
$e^{-6}<(\sum_{j=0}^{11}1/j!)^{-6}<0.002478753$. Substitution at the
positive denominator gives the three separate comparisons
\[
 \begin{aligned}
  12F_g(0)+H(0)-0.002478753\,H(12)&<11.46884199,\\
  \sqrt{24\pi}&>8.68321504,\qquad Q(0)>0.99999999999,\\
  11.46884199&<\tfrac{660403}{500000}(8.68321504)(0.99999999999).
 \end{aligned}
\]
The first and last lines involve only rational numbers from the
supplement, and the middle radical bound follows by squaring positive
sides. Consequently $\mathcal L(w)<660403/500000$. Proposition~\ref{ker:major}
gives $\rho_F(l,r)\ge 2-\mathcal L(w)>339597/500000$.
This certificate uses a different, lower-degree polynomial than the
published witness considered next; its strict inequality is retained
as an independent verified consequence of the transfer theorem.

\subsection{The published matrix witness}\label{ker:cgl}
Chirre, Gon\c{c}alves and de Laat bound the sum of the squares of the
multiplicities for $\zeta$ in \cite[Theorem~1]{CGL}. Their Corollary~2
and (6) give the simple-zero consequence for $\zeta$: $67.92\%$ under
RH, and $68.45\%$ using additional information under Dirichlet GRH.
For the fixed linear combinations studied here we use their first test
function in Proposition~\ref{ker:major}. The transfer requires the
selected integrals and rectangles of this paper, not the zero count
for $\zeta$ alone.

Take the radius $s>0$ and first $41\times41$ matrix $M$ from the ancillary
file \texttt{Z-40.txt} of \cite[Lemma~8 and \S4.1.1]{CGL}, interpreting the
recorded decimals as exact rationals. Set $v(t)=(L_i(t))_{i=0}^{40}$,
$T_0=\pi s^2$, $P_0(t)=v(t)^TMv(t)$, $A(t)=(T_0-t)P_0(t)$ and
$f(x)=A(\pi x^2)e^{-\pi x^2}$. The common scalar between this function
and the published convention cancels under normalization. Define the
linear polynomial transform $\mathcal T(t^k)=k!L_k(t)$. Expanding the
Fourier transform of $e^{-(1-z)\pi x^2}$ at $z=0$ gives
\[
 \widehat f(y)=Q_0(\pi y^2)e^{-\pi y^2},\qquad
 Q_0=T_0\mathcal T(P_0)-\mathcal T(tP_0).
\]
Indeed the transformed Gaussian is $(1-z)^{-1/2}
\exp(-\pi y^2/(1-z))$, and the coefficients follow from the Laguerre
generating function above. Equivalently, the polynomial differential
transform in Section~\ref{ker:gaussian} can be applied to the polynomials
$P_0(z/2)$ and $(z/2)P_0(z/2)$ in its variable $z=2\pi x^2$, followed
by expressing the transformed polynomial in $\pi y^2$. In the exact certificate
one computes the two rational transforms separately, leaving the real
scalar $T_0$ unrounded.

Here are the sign checks for the published data. Write
$Q_P=\mathcal T(P_0)$, $Q_{tP}=\mathcal T(tP_0)$ and let
$T_- = 3.14159265s^2$, $T_+=3.14159266s^2$; the decimal endpoints are
rational and enclose $T_0$. The coefficient certificates give strict
positivity for $P_0$, $T_-Q_P-Q_{tP}$, and $T_+Q_P-Q_{tP}$ on the
nonnegative ray. The finite covers on $[0,1024)$ have respectively
64, 56 and 56 cells, followed by a translated tail for each polynomial.
On a cell $[a/d,b/d)$ one may check the coefficients after the substitution
$t=(a+by)/(d+dy)$ with $y\ge0$, multiplying by $(d+dy)^n$ for a polynomial
of degree $n$. A positive constant and nonnegative other coefficients
prove positivity throughout the cell. On the tail the same criterion is
applied after translation by 1024. The two endpoint polynomials enclose
$Q_0$ pointwise by linear interpolation in $T_0$, irrespective of the
sign of $Q_P$. Thus $P_0,Q_0>0$ on $[0,\infty)$, including $Q_0(0)>0$.
These checks use exact coefficients, not positivity of a rounded matrix
in a floating-point calculation.

With
\[
 h(x)=\widehat f(x/s)/Q_0(0),\qquad w(u)=\widehat h(u)=sf(su)/Q_0(0),
\]
we have $h(0)=1$, $h\ge0$, and $w$ has the required two closed-band
signs, since $T_0-\pi(su)^2=T_0(1-u^2)$. Both profiles are even
Schwartz functions. Substitution gives
\begin{equation}\label{ker:cglcost}
 C(h)=\mathcal L(w)=\frac{sT_0 P_0(0)+I/(\pi s)}{Q_0(0)},
 \qquad I=\int_0^{T_0}(T_0-t)P_0(t)e^{-t}\,dt .
\end{equation}
For the strict rational comparison it suffices to majorize the
exponential by $U(t)=\sum_{k=0}^{22}(-t)^k/k!$. Since
$(e^tU(t))'=e^t t^{22}/22!\ge0$ for $t\ge0$ and $U(0)=1$,
$U(t)\ge e^{-t}$. Let $R_1,R_2$ be the rational polynomials with zero
constant term and derivatives $P_0U$ and $tP_0U$, respectively. Then
\[
 I\le J_0(T_0),\qquad J_0(z)=zR_1(z)-R_2(z).
\]
To check the strict cost bound, put $c=6604/5000$ and form the rational
polynomial $\mathcal S$ by the identity
\[
 z\mathcal S(z)=cz\bigl(zQ_P(0)-Q_{tP}(0)\bigr)
              -sz^2P_0(0)-sJ_0(z).
\]
The right side is divisible by $z$. The coefficients computed from the
original matrix give a positive constant and nonnegative higher
coefficients under the same cell substitution for $\mathcal S$ on
$[31659825/10^7,31659826/10^7)$. The rational enclosure for $\pi$ with
20 decimal places puts $T_0$ in this cell. In particular
$T_0\mathcal S(T_0)>0$. Using $T_0=\pi s^2$ and $Q_0(0)>0$, this yields
\[
 cT_0Q_0(0)>sT_0^2P_0(0)+sJ_0(T_0)
                \ge sT_0^2P_0(0)+sI,
 \qquad C(h)<c.
\]
The coefficient identities, positivity certificates and strict comparison
in this argument are checked in Lean. Proposition~\ref{ker:major} now
implies $\rho_F(l,r)\ge2-C(h)>0.6792$, proving Corollary~\ref{cor:cgl}.

For an independent numerical cross-check the supplemental program uses
outward interval arithmetic on the original matrix. It encloses the
cost in $[13207644973215,13207644973216]/10^{13}$ by integrating each
monomial using $\int_0^{T_0}t^ke^{-t}\,dt=k!(1-e^{-T_0}
\sum_{j=0}^k T_0^j/j!)$. The narrower interval is an arithmetic check;
the formal conclusion used here is the strict comparison $C(h)<1.3208$.
Neither check needs to repeat the numerical optimization or invoke the
original Julia/Arb solver.

\section{Existence of the families and boundary cases}
\begin{proposition}\label{prop:family}
For every \(J\ge1\) and every prime \(q\ge 2J+2\) there is a family satisfying all the structural assumptions of Theorem~\ref{thm:transfer}. In particular there exists a suitable prime modulus for each \(J\).
\end{proposition}
\begin{proof}
The character group of \((\mathbb Z/q\mathbb Z)^\times\) has \(q-1\) elements. Delete its trivial element and partition the remaining \(q-2\) characters by their value at \(-1\). This value is a square root of unity, so there are at most two parts. One part has at least \(J\) elements. Since the conductor divides the prime \(q\), a character in that part could be imprimitive only by having conductor one, which would make it principal. Choose \(J\) different elements and take \(b_j=1\), \(\theta_j=\arg(\overline{\epsilon_j})/2\), using \(|\epsilon_j|=1\). The unboundedness of the primes supplies the last assertion.
\end{proof}
For instance the pairs \((q,J)=(5,1),(11,4),(23,10)\) all satisfy the construction. For \(J=1\), \(F\) is a nonzero constant times one \(L\)-function, so even its local orders coincide with those of the component. The competitor sum is empty. For an example involving unequal signed coefficients, modulo five take \(\chi(2)=i\) and its conjugate. Both are odd and primitive, and the choices \(b_1=-1,\ b_2=M\) are allowed for every fixed \(M>0\). The domination threshold can depend on \(M\). The congruence construction is independent of \eqref{eq:grh}; applying the density conclusions still invokes that hypothesis.

The argument separates the distribution of the component logarithms under a weighted measure from the deterministic consequences of a bound for close pairs. Classical dominance and the one-function pair tests enter at different points. The use of one list for both counting and charging pairs allows the former distribution to control the zeros of the sum. The limiting energy is independent of the number of components because the component masses add; the height at which one component exceeds the sum of its competitors depends on the fixed coefficient ratios. Extending the argument to families varying with height would require estimates for that dependence.

\appendix
\section{A dual bound for the unit-band cost}\label{ker:dual}
Consider the following relaxation. Let $h$ range over the real even
nonnegative Schwartz functions such that $h(0)=1$ and
$\widehat h(u)\le0$ for $|u|\ge1$. The objective to be minimized is
\[
 C(h)=\widehat h(0)+\int_{-1}^{1}|u|\widehat h(u)\,du .
\]
The interior sign of $\widehat h$ is unrestricted here. This is the
normalized Schwartz subclass of the extremal problem EP1 of Carneiro,
Milinovich and Ramos~\cite[\S2, (2.1) and (2.3)]{CMR}. For the same Fourier
convention, Das, Ismoilov and Ramos~\cite[(1.9)--(1.11), Lemma 4]{DIR}
consider a related optimization with more general measures and obtain
upper bounds using reproducing kernels. Here we use positive Fourier
dual measures to prove a lower bound for the original EP1 infimum.
To bound the best guarantee
$2-C(h)$, it suffices to exhibit a positive measure agreeing with
$\delta_0+|u|\,du$ on the open band and having an inverse Fourier
transform with a large positive atom at zero and no negative part.

\begin{proposition}\label{ker:dualbound}
For every real even nonnegative Schwartz function $h$ with
$\widehat h(u)\le0$ for $|u|\ge1$ (without assuming $h(0)=1$),
\[
 C(h)\ge\frac{13200964896831}{10^{13}}h(0).
\]
In particular, if $h(0)=1$, then $100(2-C(h))\le67.99035103169$.
\end{proposition}
\begin{proof}
We describe both finite certificates. The exact rational inputs are in
\path{data/dual_p20_s20.json} and \path{data/dual_p24_s16.json} in the
numerical supplement. Let $p,s$ be positive integers,
$N=ps$ even and $d=1/s$. Reflect each of the two supplied rational
half-lists $a_0,\ldots,a_{N/2}$ and $v_0,\ldots,v_{N/2}$ to give
even $N$-periodic arrays, with each endpoint included once per period.
With $\Lambda_d(u)=(1-|u|/d)_+$ define the even $p$-periodic measure
\[
 \nu=\sum_{k\in\mathbb Z}a_k\delta_{kd}
       +\sum_{k\in\mathbb Z}v_k\Lambda_d(u-kd)\,du .
\]
Every tabulated entry is nonnegative. The two tables satisfy
$a_0=1$, $a_k=0$ for $0<k<s$, and $v_k=k/s$ for $0\le k\le s$.
The tents interpolate linearly between consecutive knots, proving
the required identity on $(-1,1)$. Possible atoms at $\pm1$ lie in
the region where the Fourier test is nonpositive.

Put $A_j=\sum_{k=0}^{N-1}a_k\cos(2\pi jk/N)$, and define $V_j$ by
replacing $a_k$ by $v_k$. Both arrays have zero sine coefficients by
reflection. The inverse Fourier transform of $\nu$ is
$\mu=\sum_{n\in\mathbb Z}c_n\delta_{n/p}$, where
\begin{equation}\label{ker:dualmodes}
 pc_n=A_n+d\left(\frac{\sin(\pi n/N)}{\pi n/N}\right)^2 V_n .
\end{equation}
At zero we use the continuous value of the quotient. Indeed, periodize
a Schwartz function in the spectral variable with period $p$ and
expand its absolutely convergent Fourier series. Pairing the series
with one period of $\nu$ gives the claimed comb, whose coefficient
at $n/p$ is $1/p$ times the character integral over that period.
The tent transform follows from
$\Lambda_d=d^{-1}\mathbf1_{[-d/2,d/2]}*\mathbf1_{[-d/2,d/2]}$.
More explicitly, for any complex Schwartz function $\varphi$, the
periodization of $\widehat\varphi$ converges uniformly and absolutely on a
period, with Fourier coefficients $p^{-1}\varphi(-n/p)$ by Fourier
inversion. Integration against the finite measure on a half-open period
and evenness of its coefficients give
$\int\widehat\varphi\,d\nu=\sum_n c_n\varphi(n/p)=\int\varphi\,d\mu$.
The coefficients $c_n$ are bounded by the mass of one period divided by
$p$, so the sum converges absolutely. This proves the pairing on the full
complex Schwartz space, before imposing parity or a sign condition.

It remains to check the signs at infinitely many Fourier indices using
finite data. Given $n\not\equiv0\pmod N$, select $1\le j\le N/2$ with
$n\equiv\pm j\pmod N$. Set $D_j=pc_j-A_j$ from
\eqref{ker:dualmodes}. Since $|n|\ge j$ and the squared sines agree,
\[
 pc_n=(1-j^2/n^2)A_j+(j^2/n^2)(A_j+D_j).
\]
This convex combination works for either sign of $V_j$. For nonzero
multiples of $N$ one has $pc_n=A_0\ge0$, whereas $pc_0=A_0+dV_0$.
It therefore suffices to check $A_j\ge0$ and $A_j+D_j\ge0$ for
$j=1,\ldots,N/2$. The supplemental computation gives
\[
\begin{array}{c|c|c|c}
 (p,s)&N&\text{inequalities checked}&c_0\\ \hline
 (20,20)&400&400&13200964896831/10^{13}\\
 (24,16)&384&384&6758556944361/5120000000000 .
\end{array}
\]
For specificity, enclose each reduced cosine angle in $[0,\pi]$ using
rational Machin bounds for $\pi$. At the midpoint evaluate its Taylor
polynomial of degree 38; an error bound is $\pi^{40}/40!$ plus the
radius of the angle interval by the Lipschitz estimate for cosine.
Round the bounds outward, then sum the full rational arrays. This is
one independent arithmetic check. The formal certificate uses rational
cosine enclosures of the folded residues with error at most $10^{-16}$,
and sums lower endpoints with the nonnegative grid weights. The factor
$d(\sin(\pi j/N)/(\pi j/N))^2$ is enclosed as
$2d(1-\cos\theta)/\theta^2$ with $\theta=2\pi j/N>0$. Accounting for both signs in interval products gives a common strict
lower bound $99/10^8$ for the tabulated inequalities. In the formal
calculation, if $a,v$ are lower bounds for $A_j,V_j$ and $b$ is a
nonnegative upper bound for the actual nonnegative tent multiplier
$m=d\,\mathrm{sinc}^2(\pi j/N)$, then $A_j+mV_j\ge a+b\min(v,0)$.
Indeed, $mV_j\ge m\min(v,0)\ge b\min(v,0)$. Here
$\mathrm{sinc}(x)=\sin(x)/x$, continuously extended at zero. This
inequality permits the exact integer tests to certify the real
trigonometric inequalities without assuming $V_j\ge0$. The means giving
$c_0$ are rational without trigonometric evaluation.

The measure $\mu$ consequently dominates $c_0\delta_0$. For every
admissible $h$, Fourier duality and the two sign conditions give
\[
 C(h)\ \ge\ \int\widehat h\,d\nu
       =\int h\,d\mu\ \ge\ c_0 h(0).
\]
The first inequality uses the sign of the omitted outer-band integral
and includes any endpoint atoms in that integral. The first grid gives
the asserted bound.
\end{proof}
We next pass from Schwartz functions to the full admissible class in
EP1, using the same formula for $C(h)$ on that class. This step is necessary because a lower bound on a subclass does
not, by itself, give a lower bound on the infimum over a larger class.
The approximation must preserve the Fourier sign at the boundary of the
unit band.

\begin{samepage}
\begin{corollary}[The full class in EP1]\label{ker:dual-full}
Let $h$ be continuous, even, nonnegative and integrable on $\mathbb R$,
with $\widehat h(u)\le0$ for $|u|\ge1$, allowing $h(0)=0$. Then
\[
 C(h)\ge \frac{13200964896831}{10^{13}}h(0).
\]
In particular, for the constant $\mathcal C_1=\inf_{h(0)>0} C(h)/h(0)$
over these admissible functions, as in \cite[(2.3)]{CMR},
\[
 1.3200964896831\le \mathcal C_1<1.3208,
\]
where the upper bound is due to Carneiro, Milinovich and Ramos and is
also certified by the witness in Section~\ref{ker:cgl}.
\end{corollary}
\end{samepage}
\begin{proof}
Write $c_*=13200964896831/10^{13}$. For every nonnegative integrable
$h$, the Fourier integral gives $|\widehat h(u)|\le\widehat h(0)$.
Since $\int_{-1}^{1}|u|\,du=1$, we have $C(h)\ge0$; this proves the
assertion when $h(0)=0$. Suppose henceforth that $h(0)>0$.
Proposition~\ref{ker:dualbound} gives the homogeneous bound for every
admissible Schwartz function.

Choose a nonzero even nonnegative $\psi\in C_c^\infty((-1/2,1/2))$.
The function
\[
 g=\frac{\psi*\psi}{(\psi*\psi)(0)}
\]
is even, nonnegative, smooth, supported inside $(-1,1)$, and satisfies
$g(0)=1$. Its inverse Fourier transform $\check g$ is a nonnegative
Schwartz function of integral one: it equals
$|\check\psi|^2/(\psi*\psi)(0)$. For $L>1$, form the convolution
\[
 h_L=h*\bigl(L\check g(L\,\cdot)\bigr),\qquad
 \widehat h_L(u)=\widehat h(u)g(u/L).
\]
Thus $h_L$ is nonnegative and even, and its Fourier transform is
compactly supported and retains the required nonpositivity outside the
unit band. Fourier inversion shows that $h_L$ has bounded derivatives
of every order, since $\widehat h_L$ is continuous with compact support.
The nonnegative kernels $L\check g(Lx)$ form an approximate identity,
so $h_L(0)\to h(0)$, and $g(u/L)\to1$ uniformly on $[-1,1]$ implies
$C(h_L)\to C(h)$. For the convergence at zero, continuity of $h$ controls
the convolution near zero; outside any fixed neighborhood the Schwartz
decay of the rescaled kernel, together with $h\in L^1$, makes its
contribution tend to zero. In particular $h_L(0)>0$ for large $L$.

Fix such an $L$. To obtain rapid decay in the spatial variable, take
\[
 \phi(x)=\frac{|\check\psi(x)|^2}{|\check\psi(0)|^2},\qquad
 H_\delta(x)=h_L(x)\phi(\delta x),\qquad \delta>0.
\]
Here $\phi$ is even, nonnegative and Schwartz, with $\phi(0)=1$;
$\widehat\phi\ge0$ has support in $[-1,1]$ and integral one.
All derivatives of $h_L$ are bounded, so $H_\delta$ is Schwartz. Its
Fourier transform is the convolution of $\widehat h_L$ with
$\delta^{-1}\widehat\phi(\cdot/\delta)$. This convolution need not retain
the sign at $|u|=1$, but it is nonpositive for $|u|\ge1+\delta$:
every frequency entering the convolution then has absolute value at
least one. The dilation
\[
 f_{L,\delta}(x)=H_\delta\bigl(x/(1+\delta)\bigr)
\]
restores the boundary, because its transform is
$(1+\delta)\widehat H_\delta((1+\delta)u)$. This is an admissible
Schwartz test with $f_{L,\delta}(0)=h_L(0)$. Hence
\[
 C(f_{L,\delta})\ge c_* h_L(0).
\]
For fixed $L$, continuity and compact support of $\widehat h_L$ give
uniform convergence of $\widehat H_\delta$ to $\widehat h_L$ as
$\delta\downarrow0$. The dilation and its prefactor do not change the
limit on $[-1,1]$. Passing first to $\delta\downarrow0$ and then to
$L\to\infty$ proves the desired inequality. The ratio set for
$h(0)>0$ is nonempty: the normalized witness of Section~\ref{ker:cgl}
belongs to it. The homogeneous lower bound makes the ratio set bounded
below, and taking its infimum gives the lower endpoint. Substitution
of that witness, with $h(0)=1$ and $C(h)<1.3208$, gives the strict upper
endpoint, in agreement with \cite[Lemma 14 and Proposition 15]{CMR}.
\end{proof}

The inequalities for $\mathcal C_1$ are unconditional Fourier-analytic
statements. They bound the guarantee $2-C(h)$ from this particular
unit-band objective for normalized tests, not the actual proportion of
simple zeros or all methods using pair-correlation information. In its
application to zeros the transfer still requires componentwise GRH.
Additional arithmetic information or a different objective can lie
outside this relaxation. For the zeta function, Xu's mixed-moment
certificates \cite[Theorem~1 and Proposition~8.1]{Xu} illustrate both
phenomena: a ceiling for a specified second-order certificate, and a
larger bound using higher moments. Those certificates do not by
themselves supply the selected cost bound or an improved transfer for
the fixed Dirichlet sum. The argument neither realizes
the dual pair as a process of zeros nor determines the exact infimum.
Both finite grid certificates, the extension to every Fourier mode,
the full complex Schwartz pairing and the approximation to the original
admissible class have Lean proofs.

\section{Verification and numerical data}
On November 28, 2026 the Work 11 RC1 proof sources were extracted into
a fresh Linux directory and rebuilt with Lean 4.36.0
(\texttt{611c117bfaf7}), mathlib (\texttt{fc4f59e577fe}),
PrimeNumberTheoremAnd (\texttt{e9906138410f}) and the public library cache.
All 533 project modules, including 343 parent modules, were compiled
from source. The build regenerated 48 modules from the original CGL
matrix and matched their fixed source hashes. Kernel replay at
\texttt{trustLevel=0} checked 7,211 safe declarations, including 6,045
theorems. Eighteen endpoint declarations matched the recorded types,
axioms and direct proof references. The check traced 241 required dependency paths. The reported transitive axioms at the
endpoints were \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

The checked endpoints include the general transfer, the cosine and
independent Gaussian consequences, the strict CGL result
(Corollary~\ref{cor:cgl}, \path{W10CGL.simple_CGL_strict}), both
periodic Fourier certificates and the full EP1 interval
(Corollary~\ref{ker:dual-full}, \path{W10CMRInterval.raw_full_EP1_bounds}).
Componentwise GRH is an explicit input to the Dirichlet conclusions.
Both EP1 endpoints are unconditional. The narrower CGL cost enclosure
in Section~\ref{ker:cgl} is a separate interval-arithmetic check.

On 29 November 2026 three endpoint developments were replayed locally
from frozen sources with empty project-object directories. Each used an
independently compiled Challenge and Comparator to compare the Solution
with it. Lean's default kernel, NanoDa and con-ron accepted the same
Solution export, with the three permitted axioms as above. The earlier V2
lower-bound run exhausted con-ron's computation limit; V3 reorganized a
local arithmetic proof and passed with the same limit.

Subsequently, the A and B developments completed their Lean module-system
ports and replays (Work 16, R2) on 30 November and 1 December 2026,
respectively. For each, a first clean
build and a second clean build from the returned frozen archive started
with zero project objects and passed Comparator and all three kernels.
The latest local records are summarized below. The independent Challenge
is included in the Lean source-file count. The con-ron counts are per run
and include library dependencies, not just new mathematical theorems.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Frozen target & Lean files & Contracts & con-ron count\\
\midrule
EP1 lower bounds (V3) & 82 & 6 & 55,983\\
Strict EP1 upper bound (A, R2) & 85 & 8 & 54,184\\
Conditional simple-zero theorem (B, R2) & 414 & 10 & 78,623\\
\bottomrule
\end{tabular}
\end{center}

For each R2 target the two runs produced identical corresponding build
artifacts and protected Challenge and Solution exports. The A and B
replays agreed on 425 and 2,070 build-artifact pairs, respectively.
The required proof-body paths (466 for A and 288 for B) were retained.
The three A controls and six B controls rejected altered statements or
an added forbidden axiom, and the original inputs were accepted again.
The ported targets retain their original statements, assumptions and
permitted axioms. The historical Work 13 con-ron counts for A and B
were 54,234 and 78,624. The available historical inventories do not
permit a complete declaration-by-declaration attribution of the count
changes. The new R2 acceptances are separate from the earlier ones.

Target B includes existence of a valid strip, finiteness of both counts
at every real height, and eventual positivity of the denominator.
The full RC2 reproduction project carries the RC1 source-verification
record; the endpoint checks above do not cover every RC2 module with
all three kernels. A separate interface test supplied global Dirichlet
GRH as a parameter. Replay with the external GRH proof term integrated
into B remains deferred. B is still conditional on componentwise GRH.

\paragraph{External verification and availability.}
The unconditional EP1 lower bound (V3) was registered by Palomar on
30 November 2026 as \cite{PalomarEP1},
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-30-000042&version=1}{PALOMAR-2026-11-30-000042 v1}.
The registered record reports successful Comparator, Lean, NanoDa and
con-ron checks and an automated statement review. Its formal statement
has only Mathlib dependencies. This is not human peer review or a
certificate of novelty. The registered proof source is available in the
\href{https://github.com/cheolminkimresearch86/ep1-lower-bound/tree/b8fc22f48081bdc0f6ae2c0e6ac9f29c9fabaa4f}{pinned GitHub repository}.
A separate \href{https://github.com/cheolminkimresearch86/ep1-lower-bound/blob/477a46eea950df71a9011ff251ad063913dc03d9/verification/THREE_KERNEL_VERIFICATION.md}{public historical verification record}
reports the 29 November local checks, not the later R2 replays.

The A and B R2 sources were released in public repositories. The initial
A submission stopped at Lake module registration, before external kernel
verification. On 1 December 2026 the Lake configuration was repaired,
without changing any Lean source, Challenge, Comparator contract,
permitted axiom or dependency pin. Clean standard \texttt{lake build
Solution} runs from empty project-object directories produced all 84
and 413 expected project modules, respectively; the frozen Challenge
is separate. The fixed public source commits were subsequently verified
by Palomar:
\begin{itemize}
\item A (strict EP1 upper bound):
\href{https://github.com/cheolminkimresearch86/ep1-upper-bound/tree/ad04520bb8a70795c480197c07c9dd8fd3c363bd}{fixed source commit \texttt{ad04520b}};
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/46579928593}{mechanical run 46579928593}, 1 December 2026.
\item B (conditional Dirichlet simple-zero bound):
\href{https://github.com/cheolminkimresearch86/dirichlet-simple-zeros/tree/1e8621ea3dfd6de2f103681c368395cca5504579}{fixed source commit \texttt{1e8621ea}};
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/47002926152}{mechanical run 47002926152}, 3 December 2026.
\end{itemize}
The downloaded mechanical reports record PASS for both fixed commits:
Comparator and the default Lean kernel and NanoDa accepted the
solutions, and con-ron accepted 54,184 and 78,623 declarations,
respectively. The reports list eight and ten compared contracts,
respectively, with the three permitted axioms listed above and only
Mathlib dependencies for each independent Challenge. Both automated
editorial reviews were reported complete without a blocking problem on
3 December 2026. Both records were subsequently registered on that date:
A as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-03-000008&version=1}{PALOMAR-2026-12-03-000008 v1},
and B as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-03-000024&version=1}{PALOMAR-2026-12-03-000024 v1}.
The public registry index confirms the registered status and the exact
source commits above. These registrations, like V3, record mechanical
verification and automated review, not human peer review.
No external check described here removes the GRH input to B.

The reader-side reconstruction packages reproduce the exact R2 sources
from the published CGL numerical input. The checks use the published
CGL matrix; we did not rerun the authors' Julia/Arb optimization.
The public source packages attribute the matrix and radius to their
original authors and omit the upstream raw numerical file and Julia
program. The repository rights notices distinguish the author's license
grant from unresolved third-party numerical-data rights; no new
third-party permission or endorsement is asserted. Independent human
peer review and historical priority remain open.

\paragraph{AI assistance.}
The research was directed by Cheolmin Kim with substantial assistance
from OpenAI and Anthropic systems in mathematical derivation,
formalization, numerical certification, critical review and exposition,
and additional comparisons using GPT, Claude and Gemini. The recorded
contributions include the rectangle approach (Gemini), the distinction
between simple and isolated zeros (Claude), and the shifted-line and
horizontal comparison arguments (GPT-assisted reconstruction). The verification
notes record the detailed provenance. OpenAI Codex also assisted with
reconstructing the release package, running the verification tools,
and preparing and typesetting this revision. The published CGL test
and the external GRH developments are contributions of their respective
authors.

\paragraph{License.}
Copyright 2026 Cheolmin Kim. The author's manuscript text
in the PDF and TeX source is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International (CC BY 4.0)}. Third-party materials retain
their respective terms.

\renewcommand{\bibliofont}{\footnotesize\linespread{0.94}\selectfont}

\end{document}